\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage{amsmath,amssymb,amsfonts,amsthm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{enumitem,booktabs}
\usepackage[margin=27mm]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{bookmark}
\usepackage[capitalize,noabbrev]{cleveref}
\hypersetup{pdfstartview={FitH},pdftitle={On meromorphic functions sharing three values IM and one value CM},pdfauthor={Pengcheng Fang, Tao Hu, Yanyang Li, Quanyu Tang, Haiqi Zhang}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{problem}{Problem}

\newcommand{\C}{\mathbb C}
\newcommand{\Chat}{\widehat{\mathbb C}}
\newcommand{\Cstar}{\mathbb C^*}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Nbar}{\overline N}
\newcommand{\dd}{\,d}
\newcommand{\disk}[2]{D(#1,#2)}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\ind}{ind}
\DeclareMathOperator{\TC}{TC}
\DeclareMathOperator{\dist}{dist}
\numberwithin{equation}{section}
\setlist[enumerate]{leftmargin=*,label=\textup{(\roman*)},itemsep=2pt,topsep=4pt}
\begin{document}
\title[The three-IM-one-CM problem]{On meromorphic functions sharing three values IM and one value CM}

\author[P.~Fang]{Pengcheng Fang}
\address{School of Mathematics, Shanghai University of Finance and Economics, Shanghai 200433, P. R. China}
\email{fpc426853@gmail.com}

\author[T.~Hu]{Tao Hu}
\address{
Department of Information, Risk, and Operations Management, McCombs School of Business, The University of Texas at Austin, Austin, TX 78712, USA}
\email{tao\_hu@utexas.edu}

\author[Y.~Li]{Yanyang Li}
\address{School of Mathematics, Southeast University, Nanjing 211189, P. R. China}
\email{liyanyang1219@gmail.com}

\author[Q.~Tang]{Quanyu Tang}
\address{School of Mathematical Sciences, University of Science and Technology of China, Hefei 230026, P.~R.~China}
\email{tangquanyu827@gmail.com}

\author[H.~Zhang]{Haiqi Zhang}
\address{School of Mathematics, Shandong University, Jinan 250100, P.~R.~China}
\email{ZHQAQ2024@outlook.com}


\begin{abstract}
We prove that if two nonconstant meromorphic functions on the complex plane share three distinct values ignoring multiplicities and a fourth value counting multiplicities, then they share all four values counting multiplicities. This gives an affirmative answer to Gundersen's three-IM-one-CM problem in full generality.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:introduction}

\subsection{Background and the main theorem}

Value-sharing problems ask how much of a meromorphic function is
determined by its fibers over finitely many values. Their early history
includes P\'olya's work on entire functions of finite order
\cite{Polya21}. Nevanlinna's four-value theorem brought these questions
into the general theory of meromorphic functions: two distinct
nonconstant meromorphic functions sharing four values with the same
multiplicities are related by a M\"obius transformation
\cite[Satz~5, p.~378]{Nevanlinna26}.

Write $\Chat=\C\cup\{\infty\}$ for the Riemann sphere and
$\Cstar=\C\setminus\{0\}$. Two meromorphic functions $f,g$ share
$a\in\Chat$ \emph{ignoring multiplicities} (IM) if
$f^{-1}(a)=g^{-1}(a)$. They share $a$ \emph{counting multiplicities}
(CM) if, in addition, the local multiplicities agree at every point
of this common fiber. For $a=\infty$, these multiplicities are pole
orders. A value omitted by both functions is shared CM.

The extent to which multiplicities can be discarded is more subtle.
Gundersen proved that three CM values and one IM value suffice
\cite[Theorem~1]{Gundersen79}. In the same paper he exhibited the pair
\[
 f(z)=\frac{e^z+1}{(e^z-1)^2},\qquad
 g(z)=\frac{(e^z+1)^2}{8(e^z-1)},
\]
which shares $0,1,-1/8,\infty$ IM and shares none of these values CM
\cite[(1)]{Gundersen79}. He subsequently established the
two-CM-two-IM theorem \cite[Theorem~1]{Gundersen83}, with a correction
in \cite{Gundersen87}. Further accounts of these results and their
proofs are given by Steinmetz \cite{Steinmetz12,Steinmetz14Corr,Steinmetz17}
and Yang and Yi \cite{YangYi03}.

The remaining question arises from Gundersen's work
\cite{Gundersen83,Gundersen87,Gundersen92} and is recorded explicitly
in \cite[Question~3.5]{Gundersen17}.

\begin{problem}\label{prob:three-im-one-cm}
If two nonconstant meromorphic functions on $\C$ share three distinct
values IM and a fourth value CM, must all four values be shared CM?
\end{problem}

We give an affirmative answer to Problem~\ref{prob:three-im-one-cm}.

\begin{theorem}\label{thm:main}
Let $f,g$ be nonconstant meromorphic functions on $\C$, and let
$a_1,a_2,a_3,a_4\in\Chat$ be pairwise distinct. If $f$ and $g$ share
$a_1,a_2,a_3$ IM and $a_4$ CM, then they share all four values CM.
\end{theorem}

No assumption on the order, lower order, or periodicity of the functions
is required. For distinct functions, Nevanlinna's four-value theorem
then gives the usual M\"obius relation. The substantive assertion of
Theorem~\ref{thm:main} is the equality of the local multiplicities.

Several earlier results impose additional restrictions on growth or
on the distribution of the shared points. Gundersen's work
\cite{Gundersen92} gives a counting criterion for the CM value.
Li and Yi study the growth of sharing pairs and derive corresponding
uniqueness consequences \cite[Theorems~1--3]{YiLi07}.
Lin and Ishizaki treat periodic pairs under growth hypotheses
\cite[Theorem~1.1]{LinIshizaki18}; further finite-order criteria and
counting estimates appear in \cite{ZhaiLi25,HuSuLi26}.
Li, Zhai and Yi state the finite-order case in
\cite[Theorem~7]{LiZhaiYi26}. Their preprint concerns pairs for which
at least one function has finite order. The proof below does not use
that result; in particular, the classification needed after rescaling
is proved here.

\subsection{Proof strategy}

The case $f\equiv g$ is immediate, so assume $f\not\equiv g$.
After a common M\"obius transformation of the target, the CM value is
$\infty$. Put
\[
 P(w)=\prod_{j=1}^3(w-a_j),\qquad
 U=\frac{(f-g)f'}{P(f)},\qquad
 V=\frac{(f-g)g'}{P(g)},\qquad
 \Psi=UV,\qquad \Phi=U/V.
\]
The function $\Psi$ is Mues' auxiliary function \cite{Mues89}.
The separate factors $U,V$ and their quotient occur in Steinmetz's
analysis of the four-value problem \cite[Section~6]{Steinmetz12}.
At a common $a_j$-point, $1\le j\le3$, of multiplicities $m,n$, the removable
value of $\Phi$ is $m/n$. This identity connects local multiplicity
information with the global behavior of an auxiliary meromorphic
function.

Rescaling by normal-family methods is a natural way to approach the
problem \cite{Zalcman75,Zalcman98,Bergweiler06}. Steinmetz's simultaneous
rescaling lemma identifies the difficulty: shared values or unequal
multiplicities may disappear in the limit, and the two limiting
functions may even coincide \cite[Section~7]{Steinmetz12}.
We therefore select a common point with unequal multiplicities
\emph{before} taking a limit. The counting estimates in
Section~\ref{sec:aux} supply many such points with bounded
multiplicities. The inverse-branch estimate in
Section~\ref{sec:branches} then produces logarithmic coordinates on
large disks, with uniform control that does not require separation
between zeros and poles of the auxiliary functions.

More precisely, Proposition~\ref{prop:selection} gives a fixed integer
$m\ge2$, a selected common point of type $(1,m)$ at the origin, and
rescaled auxiliary functions of the form
\[
 U_n(s)=\frac{\sqrt q\,e^{s/2}}{k_n(s)},\qquad
 V_n(s)=\frac{q^{-1/2}e^{-s/2}}{k_n(s)},\qquad q=1/m,
\]
where $k_n(s)/k_n(0)$ tends uniformly to $1$ on expanding disks.
Here type $(1,m)$ means that the first function takes the selected
shared value simply and the second takes it with multiplicity $m$.
If $k_n(0)\to0$, a further change of scale gives a constant auxiliary
ratio, which is excluded by Lemma~\ref{lem:constant-ratio}.
If $|k_n(0)|\to\infty$, both functions initially approach the marked
value. Lemma~\ref{lem:transport} excludes this case by estimates that
remain uniform along a real interval whose length tends to infinity.
This step is needed because convergence on fixed compact sets does
not by itself control such moving points.

When $k_n(0)$ tends to a finite nonzero limit, the limiting pair
satisfies an exponential differential system. Its sectorial behavior,
a local stable-manifold argument, and a covering-space argument for
continuous families with fixed singular values yield a rational
representation on $\Cstar$. The final algebraic argument combines
Riemann--Hurwitz, residues, and moment identities to obtain a common
rotation symmetry. After taking the quotient by this symmetry, real
monotonicity reduces the problem to Gundersen's two-CM-two-IM theorem.
Figure~\ref{fig:dependencies} records the principal dependencies.
The choices of selected points, inverse branches, and square-root
signs need not be unique; the argument uses only the uniform estimates
and the specified local multiplicities.

\begin{figure}
\centering
\tikzset{
  node distance=8mm and 4mm,
  box/.style={draw,rounded corners=1pt,align=center,
              font=\footnotesize,inner sep=4pt,text width=38mm},
  wide/.style={box,text width=80mm},
  link/.style={-{Stealth[length=1.8mm]},thin}}
\begin{tikzpicture}
\node[wide] (aux) {Auxiliary functions and counting\\
  Lemmas~\ref{lem:local}--\ref{lem:periodic}};
\node[wide,below=of aux] (select) {Inverse branches and selection\\
  Lemma~\ref{lem:branches}, Proposition~\ref{prop:selection}};
\node[box,below=12mm of select] (middle) {Exponential coefficients\\
  Proposition~\ref{prop:exponential}\\
  Proposition~\ref{prop:rational}};
\node[box,left=of middle] (left) {Constant coefficients\\
  Lemma~\ref{lem:normality}\\
  Lemma~\ref{lem:constant-ratio}};
\node[box,right=of middle] (right) {Vanishing coefficients\\
  Corollary~\ref{cor:amplitude}\\
  Lemmas~\ref{lem:tangent}, \ref{lem:transport}};
\node[wide,below=12mm of middle] (main) {Theorem~\ref{thm:main}};
\draw[link] (aux)--(select);
\draw[link] (select.south)--++(0,-4mm)-|(left.north);
\draw[link] (select)--(middle);
\draw[link] (select.south)--++(0,-4mm)-|(right.north);
\draw[link] (left.south)|-(main.west);
\draw[link] (middle)--(main);
\draw[link] (right.south)|-(main.east);
\end{tikzpicture}
\caption{The main steps of the proof.}
\label{fig:dependencies}
\end{figure}

\subsection{Organization}

Section~\ref{sec:aux} records the auxiliary functions, local
multiplicity formulas, and counting estimates.
Section~\ref{sec:branches} proves the quantitative inverse-branch
lemma, and Section~\ref{sec:selection} applies it to selected shared
points. Section~\ref{sec:normality} establishes the compactness and
vanishing-limit arguments. The exponential model is classified in
Section~\ref{sec:exponential}, and the required result for rational
functions on $\Cstar$ is proved in Section~\ref{sec:rational}.
Section~\ref{sec:proof} assembles these steps to prove the main theorem.
Appendix~\ref{sec:tests} illustrates the roles of the exceptional set
and of the connected parameter interval in the covering argument.

\subsection*{Formalization}
Theorem~\ref{thm:main} has been formalized in Lean~4 as
\texttt{ThreeIMOneCM.three\_IM\_one\_CM}.
The source code is archived in the Palomar Registry as
\href{https://palomar-registry.org/entry?id=PALOMAR-2026-11-17-000010}
{PALOMAR-2026-11-17-000010}.
The formal statement uses the usual local multiplicities at finite
values and at infinity and imposes no growth assumption.
The formal proof reorganizes some of the arguments presented here.

\subsection*{Statement on AI usage}

The authors acknowledge the use of AI tools for exploratory discussions
and language refinement during the preparation of this work.
ChatGPT assisted in developing certain technical arguments in the
proof of the main theorem. Harmonic's Aristotle and OpenAI's Codex
assisted with the Lean~4 formalization of the main theorem.

\section{Auxiliary functions and counting estimates}\label{sec:aux}

Assume throughout this section that $f\not\equiv g$ share distinct finite
values $a_1,a_2,a_3$ IM and $\infty$ CM. Set
\[
 P(w)=\prod_{j=1}^3(w-a_j),\qquad
 U=\frac{(f-g)f'}{P(f)},\qquad
 V=\frac{(f-g)g'}{P(g)},\qquad
 \Psi=UV,\qquad \Phi=U/V.
\]
For the fixed pair, write
\[
 T(r)=\max\{T(r,f),T(r,g)\},\qquad
 L(r)=\log(e+rT(r)).
\]
We use the standard notation and basic estimates of Nevanlinna theory;
see \cite[Sections~1.2--1.3, pp.~3--8]{Hayman64} and
\cite[Sections~2.1.2--2.1.3]{Steinmetz17}. Thus $N(r,h)$ counts poles and $N(r,1/h)$ counts zeros,
both with multiplicities. For $a\in\Chat$, we set
\[
N(r,a;h)=
\begin{cases}
N(r,1/(h-a)), & a\in\C,\\
N(r,h), & a=\infty.
\end{cases}
\]
We write $\overline N(r,a;h)$ for the corresponding reduced
counting function. We also write
\[
\rho(h)=\limsup_{r\to\infty}
\frac{\log^+T(r,h)}{\log r}
\]
for the order of growth, and
$h^{\#}=|h'|/(1+|h|^2)$ for the spherical derivative,
continued at poles.
Here and below, $\ord_{z_0}h$ is the order of a zero of $h$ at
$z_0$, with a negative value for a pole. A finite shared point has
type $(m,n)$ when these are its multiplicities for $f$ and $g$,
respectively. A marked point is a specified common point whose
location, shared value, and two multiplicities are retained in the
subsequent argument. We use $\log^+x=\max(\log x,0)$ for $x>0$;
the notation $u\sim v$ in a stated limit means $u/v\to1$.
All estimates with error $O(L(r))$ hold outside a set of
finite linear measure. A finite union of such exceptional sets is understood
whenever several estimates are used together.
In particular, we use the unnumbered Lemma on the Logarithmic Derivative
\cite[Section~2.2.1, p.~44]{Steinmetz17} and the truncated second main
theorem \cite[Exercise~2.20, (2.15), p.~46]{Steinmetz17}, retaining the
remainder $O(\log(e+rT(r,h)))$ outside a set of finite linear measure.
For the exceptional-set and remainder statement see also
\cite[Theorem~2.2(i), p.~34]{Hayman64}.

\begin{lemma}\label{lem:local}
The functions $U,V,\Psi$ are entire and none is identically zero.
At a finite shared $a$-point $z_0$ of multiplicities
$(m,n)$, put $d=\ord_{z_0}(f-g)$. Then
\begin{equation}\label{eq:local-finite}
 \ord_{z_0}U=\ord_{z_0}V=d-1,\qquad
 \ord_{z_0}\Psi=2d-2,\qquad
 \Phi(z_0)=\frac mn.
\end{equation}
At a common pole $z_0$ of order $k$, let $r_f,r_g$
be the leading Laurent coefficients of $f,g$. Then
$\ord_{z_0}\Psi\ge2k-2$, and for $k=1$,
\begin{equation}\label{eq:pole-value}
 \Psi(z_0)=\left(\frac1{r_g}-\frac1{r_f}\right)^2.
\end{equation}
Furthermore,
\begin{equation}\label{eq:divisor-bounds}
 N(r,\Phi)+N(r,1/\Phi)\le N(r,1/\Psi),\qquad
 N_\infty(r)-\Nbar_\infty(r)\le\tfrac12N(r,1/\Psi),
\end{equation}
where $N_\infty(r)=N(r,f)=N(r,g)$ counts the common poles
with multiplicities, and $\Nbar_\infty(r)$ denotes the
corresponding reduced counting function.
\end{lemma}

\begin{proof}
At a finite shared point, with $t=z-z_0$,
\[
 \frac{f'}{P(f)}=\frac{m}{P'(a)t}+O(1),\qquad
 \frac{g'}{P(g)}=\frac{n}{P'(a)t}+O(1).
\]
Writing $f-g=\delta t^d(1+O(t))$, $\delta\ne0$,
gives \eqref{eq:local-finite}.

At a common pole, put $t=z-z_0$ and
$d=\ord_{z_0}(f-g)\ge-k$. Since
\[
 f=r_ft^{-k}(1+O(t)),\quad
 g=r_gt^{-k}(1+O(t)),\quad
 f-g=\delta t^d(1+O(t)),
\]
we obtain
\[
 U=-\frac{k\delta}{r_f^2}t^{d+2k-1}(1+O(t)),
 \qquad
 V=-\frac{k\delta}{r_g^2}t^{d+2k-1}(1+O(t)).
\]
Thus $\ord_{z_0}\Psi=2d+4k-2\ge2k-2$.
For $k=1$, the expansion
$f-g=(r_f-r_g)t^{-1}+O(1)$ yields
\eqref{eq:pole-value}.

At all other points, $U,V$ are holomorphic;
neither vanishes identically. Hence $U,V,\Psi$
are nonzero entire functions. Since
\[
 |\ord_zU-\ord_zV|
 \le\ord_zU+\ord_zV=\ord_z\Psi,
\]
the first inequality in \eqref{eq:divisor-bounds}
follows. The second follows from the pole estimate.
\end{proof}

At a shared point of type $(1,m)$ over $a$, the same calculation gives the useful
identity
\[
 U(z_0)=\frac{f'(z_0)}{P'(a)},\qquad
 V(z_0)=\frac{m f'(z_0)}{P'(a)},\qquad \Phi(z_0)=1/m.
\]

\begin{lemma}\label{lem:small}
We have $T(r,\Psi)=O(L(r))$. If $\Phi$ is nonconstant and
$A=\Phi'/\Phi$, then
\begin{equation}\label{eq:small-coefficients}
 \begin{split}
 1+T(r,A)+T(r,1/A)+T(r,\Psi)+T(r,1/\Psi)
 +N(r,\Phi)+N(r,1/\Phi)=O(L(r)).
 \end{split}
\end{equation}
\end{lemma}
\begin{proof}
The Mues estimate $T(r,\Psi)=O(L(r))$ follows from
\cite[(3.32) and Exercise~3.25, p.~99]{Steinmetz17}; see also
\cite{Mues89} and \cite[Sections~1--2]{Steinmetz12}.
The identity $\Phi=f'P(g)/(g'P(f))$ and the derivative estimate
$T(r,h')\le2T(r,h)+O(L(r))$ for $h=f,g$
\cite[Section~2.2.4, p.~47]{Steinmetz17} yield
$T(r,\Phi)\le10T(r)+O(L(r))$. Hence the logarithmic-derivative lemma
\cite[Section~2.2.1, p.~44]{Steinmetz17} gives $m(r,A)=O(L(r))$.
The poles of $A=\Phi'/\Phi$ are simple and occur only at zeros or poles
of $\Phi$. By \eqref{eq:divisor-bounds},
\[
 N(r,A)\le N(r,\Phi)+N(r,1/\Phi)
          \le N(r,1/\Psi)=O(L(r)).
\]
Thus $T(r,A)=O(L(r))$. Applying the first main theorem to the reciprocals
of $A$ and $\Psi$ completes the proof.
\end{proof}

The following counting estimates are consequences of the inequalities of
Mues and Rudolph in Steinmetz's Key Lemma
\cite[Section~4, (Ra) and (Rf)]{Steinmetz12}. The related $4/5$ uniqueness threshold appears in
\cite{Gundersen92} and
\cite[Theorem~3.15, third condition, p.~103]{Steinmetz17};
the quantitative estimate below follows from (Ra). We pass from reduced to
full pole counting and retain a bounded-multiplicity consequence in a
form convenient for the selection argument.

\begin{lemma}\label{lem:counts}
Suppose that the four values are not all shared CM. Let $D_a(r)$ be the integrated reduced counting function of common $a$-points
at which the multiplicities differ, and put $D(r)=\sum_aD_a(r)$. Then
\begin{equation}\label{eq:count-bounds}
 N_\infty(r)\le\frac45T(r)+O(L(r)),\qquad
 2T(r)\le3D(r)+O(L(r)).
\end{equation}
Let $D_*(r)$ count such points outside the zero set of $\Psi$ whose maximum
multiplicity is at most $12$. Then
\begin{equation}\label{eq:marked-density}
 D_*(r)\ge\frac{5}{21}T(r)-O(L(r)).
\end{equation}
Every point counted by $D_*$ has type $(1,m)$ or $(m,1)$, with $2\le m\le12$.
\end{lemma}
\begin{proof}
Put $a_4=\infty$. For $j=1,\ldots,4$, set
\[
 B_j(r)=\overline N(r,a_j;f)
       =\overline N(r,a_j;g),
 \qquad
 S_j(r)=N_s(r,a_j),
\]
where $N_s(r,a_j)$ counts the common $a_j$-points
that are simple for both functions. We suppress
the argument $r$ when no confusion arises. Nevanlinna's four-value
counting identity \cite[Section~1, (Nb)]{Steinmetz12}
(see also \cite[Exercise~3.23, p.~97]{Steinmetz17}) gives
\[
 \sum_{j=1}^4 B_j=2T(r)+O(L(r)).
\]
Lemmas~\ref{lem:local} and~\ref{lem:small} imply
\[
 B_4-S_4=O(L(r)),\qquad N_\infty(r)-B_4=O(L(r)),\qquad
 D(r)=\sum_{j=1}^4(B_j-S_j)+O(L(r)).
\]
Indeed, a common multiple pole, or a finite shared point of equal
multiplicity at least two, is a zero of $\Psi$. Their reduced counts are
therefore $O(L(r))$, and the full excess pole count is controlled by
\eqref{eq:divisor-bounds}.

Since the values are not all shared CM, Steinmetz's Key Lemma applies in
its nontrivial alternative. Inequality (Ra), with the CM value as the
first index, yields
\[
 \tfrac32 S_4+S_j\le B_4+B_j+O(L(r)),\qquad j=1,2,3.
\]
Adding these inequalities gives
\[
 \tfrac52 B_4+\sum_{j=1}^3S_j\le2T(r)+O(L(r)),
\]
which proves the pole bound in \eqref{eq:count-bounds}. Inequality (Rf)
gives $3\sum_jS_j\le2\sum_jB_j+O(L(r))$, and consequently
\[
 D(r)\ge\tfrac13\sum_{j=1}^4B_j-O(L(r))
       =\tfrac23T(r)-O(L(r)).
\]
In particular, the second estimate in \eqref{eq:count-bounds} holds.

A common point of unequal multiplicities whose maximum multiplicity is greater than $M$ contributes at least
$M+2$ to the six full finite-fiber counts of $f,g$. Its reduced count is
therefore at most $6T(r)/(M+2)+O(1)$. Taking $M=12$ and deleting the zeros
of $\Psi$ gives
\[
 D_*(r)\ge\left(\tfrac23-\tfrac6{14}\right)T(r)-O(L(r))
          =\tfrac{5}{21}T(r)-O(L(r)),
\]
which is \eqref{eq:marked-density}. At a point retained in this count,
\eqref{eq:local-finite} gives $\ord(f-g)=1$, so the smaller multiplicity
is one. This proves the last assertion.
\end{proof}

The constant-ratio conclusion is also contained in the auxiliary-function
analysis of \cite[Section~6]{Steinmetz12}. We include the argument in the
present notation, with the error term needed below.

\begin{lemma}\label{lem:constant-ratio}
If $\Phi$ is constant, the four shared values are all CM.
\end{lemma}
\begin{proof}
Write $\Phi=c\in\Cstar$. For $c=1$ the conclusion follows from
\eqref{eq:local-finite}. Suppose $c\ne1$ and the multiplicities differ at a common point. Precomposition
with $z_*-1+e^t$, where $z_*$ is such a point, preserves the unequal multiplicities and the
constant ratio, and gives $T(r)\ge c_0r$ for a positive constant $c_0$.
After renaming the pair, $L(r)=o(T(r))$.

Since $U=cV$ and $UV=\Psi$, the characteristics of $U,V$ and their
reciprocals are $O(L)$. Put $s_1=a_1+a_2+a_3$ and $\sigma=f+g$. For any
finite shared value $a$, division of the quadratic polynomial $P(w)/(w-a)$
gives
\[
 \frac{f'}{f-a}-c\frac{g'}{g-a}=U(\sigma-s_1+a).
\]
Thus $m(r,\sigma)=O(L(r))$, and the logarithmic-derivative lemma gives
$m(r,\sigma')=O(L(r))$. Put $J=\sigma'/V$; then $m(r,J)=O(L(r))$.
Adding the defining equations for $U,V$ gives
\[
 cP(\sigma-g)+P(g)-(\sigma-2g)J=0.
\]
As a polynomial in $g$, its leading coefficient is $1-c\ne0$, and its
remaining coefficients have proximity $O(L)$. The elementary root bound for
a monic polynomial yields $m(r,g)+m(r,f)=O(L(r))$. Consequently
$T=N_\infty+O(L)\le4T/5+O(L)$ by \eqref{eq:count-bounds}, contrary to
$L=o(T)$.
\end{proof}

For a holomorphic source map $h$, direct differentiation gives
\begin{equation}\label{eq:covariance}
 U_{f\circ h,g\circ h}=h' U\circ h,\quad
 V_{f\circ h,g\circ h}=h' V\circ h,\quad
 \Psi_{f\circ h,g\circ h}=(h')^2\Psi\circ h,\quad
 \Phi_{f\circ h,g\circ h}=\Phi\circ h.
\end{equation}
All multiplicities are multiplied by the same local degree of $h$.

\begin{lemma}\label{lem:periodic}
If a counterexample to Theorem~\ref{thm:main} exists, there is a
$2\pi i$-periodic counterexample of infinite order, with nonconstant $\Phi$
and $T(r)\ge c r$ for all sufficiently large $r$.
\end{lemma}
\begin{proof}
Normalize the CM value to $\infty$, select a common point $z_*$ of unequal multiplicities, and use
$h(t)=z_*-1+e^t$. The same unequal multiplicities occur at every $2\pi i k$. Counting these points
gives the stated lower bound. If $\Psi_0$ denotes the original
Mues function, then the new one is
\[
 \Psi_h(t)=e^{2t}\Psi_0(z_*-1+e^t).
\]
It is a nonzero entire periodic function tending to zero on the negative
real axis. If both composed functions had finite order,
Lemma~\ref{lem:small} would make $\Psi_h$ a polynomial: the bound
$T(r,\Psi_h)=O(\log r)$ extends across the finite-measure exceptional set
by monotonicity. A periodic polynomial is constant, and the stated limit
would make it zero. This is impossible. The ratio is nonconstant by
Lemma~\ref{lem:constant-ratio}.
\end{proof}

\section{Quantitative inverse branches}\label{sec:branches}

We write $\disk zr=\{w:|w-z|<r\}$. The following finite-disk lemma uses
characteristics at one outer radius only; no growth assumption is involved.

\begin{lemma}\label{lem:branches}
Let $1\le r<R\le r+1$, $\Delta=R-r$, and let $\Phi$ be nonconstant and
meromorphic on a neighborhood of $\overline{\disk0R}$. Put
$A=\Phi'/\Phi$, and let $\Psi\not\equiv0$ be meromorphic there. Set
\[
 \begin{split}
 M={}&1+T(R,A)+T(R,1/A)+T(R,\Psi)+T(R,1/\Psi)\\
     &+N(R,\Phi)+N(R,1/\Phi),\\
 B={}&C_0(1+R)^3(1+\Delta^{-1})^4(1+M)^3.
 \end{split}
\]
Here $C_0$ is a sufficiently large absolute constant, fixed throughout
the proof. For every $q\in\Cstar$, with at most $CB^{26}$ exceptions, each distinct
$q$-point $z$ of $\Phi$ in $\overline{\disk0r}$ admits a univalent map
$\gamma:\disk0{B^6/2}\to\disk0R$ satisfying $\gamma(0)=z$ and
\begin{equation}\label{eq:inverse-sheet}
 \Phi(\gamma(s))=q e^s.
\end{equation}
The image lies in a disk on which $A$ and $\Psi$ are holomorphic and
zero-free. Choose a square root of $\Psi$ on that disk and put
$K=A/\sqrt\Psi$. Then
\begin{equation}\label{eq:sheet-control}
 |\log|K(z)||\le9B^2,\qquad
 \sup_{|s|<B^6/2}
 \left|\log\frac{K(\gamma(s))}{K(z)}\right|\le12B^{-3},
\end{equation}
where the second logarithm vanishes at $s=0$. The constant $C$ is
absolute and, in particular, independent of $q$ and of separations
between divisor points.
\end{lemma}

\begin{proof}
All characteristics in this lemma use the classical $T=m+N$
normalization. Their monotonicity follows from
\cite[Corollary~1 to Theorem~1.3, p.~8]{Hayman64}.
For Poisson's and Jensen's formulas see
\cite[Theorem~1.1 and (1.5), pp.~1--3]{Hayman64}.
The differentiated Poisson--Jensen formula
\cite[(2.2), p.~36]{Hayman64} is applied to the exponentials of the
holomorphic factors below. We keep the constants explicit where an
exponential bound is needed.

\medskip\noindent\textbf{1. Divisors and the holomorphic factors.}
Choose $R_1\in[r+3\Delta/4,r+7\Delta/8]$ so that its boundary avoids
all zeros and poles of $\Phi,A,\Psi$. Let $n_\Sigma$ be their total
multiplicity in $\disk0{R_1}$, summing separately over the three functions,
and put $N=\max(1,n_\Sigma)$. Each nonzero divisor point in that disk
contributes at least $\log(R/R_1)\ge\Delta/(8R)$ per unit multiplicity
to the appropriate counting function at $R$. A divisor at zero contributes
$\log R\ge\log(R/R_1)$. Since $R>1$, these contributions are nonnegative.
It follows that
\[
 N\le1+8RM/\Delta.
\]
Factoring out the divisors gives
\[
 \Phi=e^H R_\Phi,\qquad A=e^hR_A,\qquad \Psi=e^pR_\Psi,
\]
where $H,h,p$ are holomorphic on a neighborhood of
$\overline{\disk0{R_1}}$. The rational factors are products of monic
linear factors and their reciprocals. The sum of their numerator and
denominator degrees is $n_\Sigma\le N$. Let $\Sigma$ be the union of
these divisor supports.

For $1\le\rho\le R$ and $|\alpha|<\rho$, Jensen's formula gives
\[
 \frac1{2\pi}\int_0^{2\pi}
   |\log|\rho e^{it}-\alpha||\,dt
 \le\log\rho+2\log2\le 10+\log(3R).
\]
Indeed, after factoring out $\rho$, the remaining logarithm has mean
zero and positive part at most $\log2$. Also
\[
 \frac1{2\pi}\int_0^{2\pi}
 \bigl(|\log|A(R_1e^{it})||+|\log|\Psi(R_1e^{it})||\bigr)\,dt\le M,
\]
since $|\log|v||=\log^+|v|+\log^+|1/v|$ and the four
characteristics are nondecreasing. Put
\[
 P_0=\frac{100R}{\Delta^2}
       \{M+N(10+\log(3R))\}.
\]
The Poisson and Schwarz formulas, on $|z|\le r+\Delta/2$, give
\begin{equation}\label{eq:poisson-slack}
 |\Re h|+|\Re p|+|h'|+|p'|\le P_0\le B/1000.
\end{equation}
For the first inequality, the Poisson kernel is bounded by $8R/\Delta$
and the derivative of the Schwarz kernel by $32R/\Delta^2$.
For the numerical inequality, write $u=1+R$,
$v=1+\Delta^{-1}$, and $w=1+M$. Then
\[
 N\le9uvw,\qquad P_0\le C u^3v^3w.
\]
Thus $P_0\le B/1000$ and $N\le B$ once $C_0$ is sufficiently large.

Set $\delta=\Delta/[100(N+1)]$. The forbidden intervals of radii
within distance $\delta$ of the moduli of points of $\Sigma$ have total
length at most $2N\delta<\Delta/50$. Hence some
$\sigma\in[r+\Delta/4,r+\Delta/2]$ has
$\dist(\{|z|=\sigma\},\Sigma)\ge\delta$.
On this circle all linear factors have modulus between $\delta$ and $3R$.
Since $H'=A-R_\Phi'/R_\Phi$ is holomorphic, the maximum principle yields
\[
 \max_{|z|\le r+\Delta/4}|H'(z)|
 \le \exp\{P_0+N\log(3R/\delta)\}+N/\delta\le e^B.
\]
Indeed, $\delta^{-1}\le1000uv^2w$, and
\[
 P_0+N\log(3R/\delta)+\log(2+N/\delta)
 \le C u^3v^3w^2.
\]
Choosing the absolute constant $C_0$ sufficiently large makes the
last expression at most $B/10$.

\medskip\noindent\textbf{2. Counting points near an arbitrary divisor cluster.}
Let $\eta=e^{-4B}$. Start with the closed $\eta$-disks about the points
of $\Sigma$. Two intersecting disks can be replaced by a disk containing
both, with radius at most the sum of their radii. Repeating this operation
leaves at most $N$ disks and does not increase the sum of radii.
An arbitrarily small enlargement followed, if necessary, by further
merging gives disks with disjoint closures and total radius less than
$2N\eta$. Their boundaries may be chosen to contain no divisor or
$q$-point: the relevant sets are finite on compact subsets, and the final
radii have positive freedom of choice. Every retained disk meeting
$\overline{\disk0r}$ is contained in $\disk0{r+\Delta/4}$, since its
diameter is less than $4N\eta<\Delta/4$.

We use the following elementary form of the curvature--index inequality.
If $\Gamma$ is a regular closed $C^2$ plane curve avoiding $q$, then
\begin{equation}\label{eq:curvature-index}
 2\pi|\ind(\Gamma,q)|\le\TC(\Gamma),
\end{equation}
Here $\ind(\Gamma,q)$ is the winding number of $\Gamma$ about $q$,
and $\TC(\Gamma)$ is the total absolute curvature, equivalently the
total variation of the tangent angle. To verify it, let
$k=\ind(\Gamma,q)$. For almost every direction $\theta$ modulo $\pi$,
the equation $\Re(e^{-i\theta}(\Gamma-q))=0$ has at least $2|k|$
solutions: the argument of $\Gamma-q$ has total increment $2\pi k$.
Periodic Rolle's theorem gives at least $2|k|$ zeros of the derivative
of this projection. Integrating their number over $0\le\theta<\pi$
gives the total variation of the tangent angle, by the one-dimensional
change-of-variables formula. This is $\TC(\Gamma)$ and proves
\eqref{eq:curvature-index}. Only real-analytic regular curves are needed
below, so the exceptional directions and any constant-angle portions
can also be handled by an arbitrarily small perturbation.

Let $\Gamma_0$ be a boundary circle of one of the disks meeting
$\overline{\disk0r}$. The curve $\Phi(\Gamma_0)$ is finite and regular:
$\Phi,A$ are finite and nonzero on $\Gamma_0$, and $\Phi'=\Phi A$.
The variation of $\arg(z-\alpha)$ along any circle avoiding $\alpha$
is at most $2\pi$. For an interior point the argument is monotone with
increment $2\pi$; for an exterior point its total variation is
$4\arcsin(s/|c-\alpha|)<2\pi$, where $c,s$ are the center and radius.
Using
\[
 \Phi'=e^{H+h}R_\Phi R_A
\]
and adding the $2\pi$ variation of the source tangent, we therefore obtain
\[
 \TC(\Phi(\Gamma_0))
 \le2\pi(N+1)+2\pi\operatorname{rad}(\Gamma_0)(e^B+B)<2\pi(N+2).
\]
The last error is less than $1$, since
$\operatorname{rad}(\Gamma_0)<2N e^{-4B}$ and $N\le B$.
Adding the pole count to the index in the argument principle shows
that the number of $q$-points inside $\Gamma_0$, counted with
multiplicity, is at most
\[
 N+|\ind(\Phi(\Gamma_0),q)|\le2N+2.
\]
Thus the union of all the small disks contains at most
$N(2N+2)\le4B^2$ $q$-points in the inner disk.

\medskip\noindent\textbf{3. Separation and packing of the remaining bad points.}
For a point $z$ outside the small disks, put
$d(z)=\min(1,\dist(z,\Sigma))$, with $d(z)=1$ if $\Sigma$ is empty.
Then $\eta\le d(z)\le1$. For $z\in\overline{\disk0r}$ and
$|w-z|\le d(z)/B^4$, each divisor is at distance at least $d(z)/2$
from $w$. The disk in the original variable is contained in $\disk0{r+\Delta/2}$.
Logarithmic differentiation of the factors and \eqref{eq:poisson-slack}
give
\begin{equation}\label{eq:log-local}
 \left|\frac{A'(w)}{A(w)}\right|+
 \left|\frac{\Psi'(w)}{\Psi(w)}\right|
 \le B+\frac{2N}{d(z)}\le\frac{8B}{d(z)}.
\end{equation}
At the center, $\eta\le|z-\alpha|\le3R$ for each divisor point and
$\log(3R)\le B$. Hence
\begin{equation}\label{eq:central-log-bound}
 |\log|A(z)||\le6B^2,\qquad |\log|\Psi(z)||\le6B^2.
\end{equation}
This proves the first bound in \eqref{eq:sheet-control} whenever the
local square root is defined.

Call $z$ good if $|A(z)|>B^{10}/d(z)$. At any other $q$-point outside
the small disks, take a logarithm $W=\log\Phi$ on
$\disk z{d(z)/(100B^{11})}$. The derivative $W'=A$ is nonzero there.
Integrating \eqref{eq:log-local} shows that
$A(w)/A(z)$ has positive real part throughout this disk. Integration on
straight segments then proves that $W$ is univalent. Moreover
\[
 |W(w)-W(z)|
 \le \frac{2|A(z)|d(z)}{100B^{11}}
 \le\frac1{50B}<\pi.
\]
Two $q$-points would give logarithms differing by an integral multiple
of $2\pi i$; the last bound and univalence exclude a second one.

Consequently the bad $q$-points with $d\ge1/2$ have mutual separation
at least $(200B^{11})^{-1}$. Packing half-sized disjoint disks gives
at most $C(r+1)^2B^{22}$ such points. In a layer
$2^{-j-1}\le d<2^{-j}$, the points lie in the union of $N$ disks of
radius $2^{-j}$ about $\Sigma$ and have mutual separation at least
$2^{-j-1}/(100B^{11})$. Assigning each point to one of these disks and
packing within it gives at most $CNB^{22}$ points in the layer.
Since $d\ge e^{-4B}$, there are at most $CB$ layers. Altogether,
including the small disks,
\[
 \#\{\hbox{bad $q$-points in }\overline{\disk0r}\}
 \le4B^2+C(r+1)^2B^{22}+CN B^{23}\le CB^{26}.
\]
No minimum separation between the divisor points was used.

\medskip\noindent\textbf{4. The inverse disk at a good point.}
Let $z$ be good and put $\rho=d(z)/B^4$.
On a neighborhood of $\overline{\disk z\rho}$ the functions
$\Phi,A,\Psi$ are holomorphic and zero-free. With the branches normalized
at $z$, \eqref{eq:log-local} gives
\[
 \left|\log\frac{A(w)}{A(z)}\right|\le8B^{-3},\qquad
 \left|\log\frac{\Psi(w)}{\Psi(z)}\right|\le8B^{-3}.
\]
In particular $|A(w)/A(z)-1|<1/4$. A logarithm $W$ of $\Phi$ is
univalent there, by the same straight-segment argument, and
\[
 |W(w)-W(z)-A(z)(w-z)|<\tfrac14|A(z)|\rho
       \quad (|w-z|=\rho).
\]
Rouch\'e's theorem, applied to $W-W(z)-s$, shows that the image of
$W-W(z)$ contains $\disk0{3|A(z)|\rho/4}$. Its radius is greater
than $3B^6/4$. Inverting on $\disk0{B^6/2}$ gives $\gamma$ and
\eqref{eq:inverse-sheet}. The disk in the original variable is simply connected, so it
supports a square root of $\Psi$. Finally
\[
 \log\frac{K(w)}{K(z)}
 =\log\frac{A(w)}{A(z)}-\frac12\log\frac{\Psi(w)}{\Psi(z)}
\]
has modulus at most $12B^{-3}$. Together with
\eqref{eq:central-log-bound}, this proves \eqref{eq:sheet-control}.
\end{proof}

\section{Selection of shared points with unequal multiplicities}\label{sec:selection}

\begin{proposition}\label{prop:selection}
For the periodic counterexample in Lemma~\ref{lem:periodic}, there are
$B_n\to\infty$, a finite shared value $a$, an integer $2\le m\le12$, and
univalent maps $\gamma_n$ on $\disk0{B_n^6/2}$ such that, after interchanging
$f,g$ if necessary,
\[
 \Phi(\gamma_n(s))=q e^s,\qquad q=1/m,
\]
and $F_n=f\circ\gamma_n$, $G_n=g\circ\gamma_n$ have a marked $(1,m)$
point over $a$ at zero. Their auxiliary functions satisfy
\begin{equation}\label{eq:selected-coefficients}
 U_n(s)=\frac{\sqrt q\,e^{s/2}}{k_n(s)},\qquad
 V_n(s)=\frac{q^{-1/2}e^{-s/2}}{k_n(s)},
\end{equation}
where $k_n$ is zero-free and
\begin{equation}\label{eq:selected-control}
 |\log|k_n(0)||\le9B_n^2,\qquad
 \sup_{|s|<B_n^6/2}\left|\log\frac{k_n(s)}{k_n(0)}\right|
 \le12B_n^{-3}.
\end{equation}
\end{proposition}
\begin{proof}
Translate the source so that the origin avoids the shared fibers and all
zeros and poles of $\Phi,A=\Phi'/\Phi,\Psi$. There is then $r_*>0$ such
that every marked point has modulus at least $r_*$. By
\eqref{eq:marked-density} and $L=o(T)$, the number $n_*(r)$ of distinct
marked points satisfies
\begin{equation}\label{eq:distinct-marks}
 n_*(r)\ge c\,T(r)/\log r
\end{equation}
for all sufficiently large admissible radii, because
$D_*(r)\le n_*(r)\log(r/r_*)$.

Let $E$ be the common finite-measure exceptional set in
\eqref{eq:small-coefficients} and \eqref{eq:distinct-marks}. The function $L$ is continuous and nondecreasing, with $L\ge1$.
The classical Borel lemma \cite[Lemma~1.1, p.~354]{HalburdKorhonen10}
therefore supplies a set $E_0$ of finite linear measure such that
\[
 L(r+1/L(r))\le2L(r)\qquad(r\notin E_0).
\]

The one-sided maximal set
\[
 E^*=\left\{r\ge1:\sup_{h>0}\frac{|E\cap[r,r+h]|}{h}>\frac14\right\}
\]
has finite measure. The usual disjoint-interval covering argument gives
$|E^*|\le20|E|$. If $r\notin E\cup E_0\cup E^*$, the upper half of
$[r,r+1/L(r)]$ contains $R\notin E$. Consequently
\[
 \frac1{2L(r)}\le R-r\le\frac1{L(r)},\qquad
 L(R)\le2L(r),\qquad M(R)\le C L(r).
\]
Here $M(R)$ is the coefficient expression in Lemma~\ref{lem:branches}.
Its parameter therefore satisfies
\begin{equation}\label{eq:B-growth}
 B\le C r^3L(r)^7.
\end{equation}

Infinite order supplies admissible $r_n\to\infty$ with
$\log T(r_n)/\log r_n\to\infty$. This remains true outside any prescribed
finite-measure set: move an initial radius to a point outside that set in
$[r,r+1]$ and use monotonicity. From \eqref{eq:B-growth},
\[
 B_n^{26}=O(r_n^{78}L(r_n)^{182})
             =o\bigl(T(r_n)/\log r_n\bigr).
\]
The marked ratio values belong to the fixed set
$\{2,\ldots,12,1/2,\ldots,1/12\}$. Lemma~\ref{lem:branches} and
\eqref{eq:distinct-marks} therefore give good marked points. Take a
subsequence with fixed value, orientation and multiplicity.
Interchanging the two maps replaces $\Phi$ by $1/\Phi$ and the logarithmic
coordinate by its negative, without changing the estimates.

Set $k_n=(A/\sqrt\Psi)\circ\gamma_n$. Choose the square-root sign so that
$U(\gamma_n(s))/\sqrt{\Psi(\gamma_n(s))}=\sqrt q\,e^{s/2}$.
The two sides have the same square, so agreement at zero gives agreement
throughout. Since $\gamma_n'=1/(A\circ\gamma_n)$, covariance
\eqref{eq:covariance} proves \eqref{eq:selected-coefficients};
\eqref{eq:selected-control} is \eqref{eq:sheet-control}.
\end{proof}

\section{Normal families and vanishing limits}\label{sec:normality}

All sharing statements in this section concern the same four fixed values.
The functions may initially be defined on disks exhausting the plane.

\begin{lemma}\label{lem:normality}
Let $(f_n,g_n)$ be pairs of distinct nonconstant meromorphic functions
sharing $a_1,a_2,a_3$ IM and $\infty$ CM. Suppose that $\Psi_n$ is locally bounded
and $\Phi_n$ converges spherically locally to $\phi$. The two sequences are
normal near every point where $\phi\ne1$. They are also normal at a simple
$1$-point of a nonconstant $\phi$, provided $\Psi_n$ is eventually zero-free
in a neighborhood of that point.

If both limits are nonconstant, the four IM relations and the CM pole
relation pass to the limits. Suppose also that a fixed point $z_0$ has type $(1,m)$ over a fixed
finite shared value for every pair, with $m\ge2$. If $f_n'(z_0)$ converges
to a nonzero limit, then the limiting orders at $z_0$ are $1$ and
at least $m$.
\end{lemma}
\begin{proof}
We use the simultaneous rescaling argument in
\cite[Section~7, Rescaling Lemma]{Steinmetz12}.
First, normality of one member of a sharing pair implies normality
of the other. Otherwise Zalcman's rescaling lemma
\cite[Section~2, pp.~216--217]{Zalcman98}, in its unweighted form, applied
to the nonnormal member, produces a nonconstant meromorphic function on
$\C$, whereas the normal member tends to a constant on the same scale.
Hurwitz's theorem then makes the nonconstant limit omit at least three
values, contrary to Picard's theorem. The same observation shows that a
pair of global limits cannot have exactly one nonconstant member.

If a pair is nonnormal at $z_0$, rescale one member to obtain a
nonconstant Zalcman limit. On the rescaled domains that sequence is normal,
so the preceding observation gives normality of its companion. Passing to
a subsequence produces simultaneous limits $F,G$, both nonconstant. The rescaled Mues
functions tend to zero because they acquire the factor $\rho_n^2$.
At ordinary points the defining identity gives $F=G=H$. Where
$P(H)H'\ne0$, the quotient defining $\Phi_n$ tends to $1$. This contradicts
$\phi(z_0)\ne1$.

Suppose next that $\phi-1$ has a simple zero at $z_0$. On a sufficiently
small disk, $\Phi_n-1$ has exactly one zero, counted with multiplicity.
Zero-freeness of $\Psi_n$ gives $\min(m,n)=1$ at every finite shared point
there. Since $m/n$ is close to $1$, both multiplicities equal $1$; hence
every such point is a zero of $\Phi_n-1$. A hypothetical nonnormal sequence would again yield a common
nonconstant rescaled limit $H$. This function takes the three finite
shared values at at least two distinct finite source points. For a
transcendental function this follows from Picard's theorem; for a rational
function of degree $d$, the three fibers have degree $3d$, of which at
most $d$ lies at infinity and at most $d$ at any single finite point.
Hurwitz's theorem now produces two zeros of $\Phi_n-1$ in the small disk,
a contradiction.

IM sharing passes by Hurwitz. Near a limiting pole, apply Rouch\'e's
theorem to the reciprocals on a disk containing no other limiting poles.
The total pole orders of the approximants agree, so the limiting orders
agree. At a finite marked point, convergence is Euclidean; the derivative
condition preserves the first simple zero and the first $m$ vanishing
Taylor coefficients of the second member. On exhausting disks, the companion argument rules
out a constant second global limit.
\end{proof}

We need a compactness statement for a degenerate differential system.

\begin{lemma}\label{lem:scalar}
Let $a_n,b_n$ be holomorphic on a domain and converge locally uniformly
to nowhere-zero functions $a,b$. Put $c_n=a_n-b_n$ and $c=a-b$.
Every sequence of holomorphic solutions $H_n$ of
\begin{equation}\label{eq:scalar}
 c_nH_n(H_n-1)H_n''-c_n'H_n(H_n-1)H_n'
 -\{c_n(3H_n-1)+b_n\}(H_n')^2=0
\end{equation}
is a normal family.
\end{lemma}
\begin{proof}
A nonconstant Zalcman limit $h$ of \eqref{eq:scalar} satisfies
$b(z_0)(h')^2=0$ if $c(z_0)=0$. Otherwise it satisfies
\begin{equation}\label{eq:scalar-limit}
 h(h-1)h''-(3h-1+k)(h')^2=0,\qquad k=b(z_0)/c(z_0).
\end{equation}
The function $h$ is entire, since a nonconstant spherical limit of
holomorphic functions has no poles. At a zero of $h$ of order $p$, comparison gives $k=1/p$;
at a zero of $h-1$ of order $q$, it gives $k=-1-1/q$. Thus $h$ cannot take
both $0$ and $1$, and Picard's theorem prevents it from omitting both.

If $h$ takes $0$ and omits $1$, its entire $p$-th root omits all $p$-th
roots of unity, so $p=1$. Equation~\eqref{eq:scalar-limit} then gives
$((h-1)^{-2})''=0$. A zero-free entire affine function is constant, a
contradiction. The other case similarly gives $q=1$ and $(h^{-2})''=0$.
This proves normality.

\end{proof}

We apply the scalar normality statement to a pair of equations.

\begin{corollary}\label{cor:amplitude}
Let $a_n,b_n$ be holomorphic on disks centered at zero whose radii
tend to infinity, and suppose that they converge locally uniformly
to nowhere-zero functions. Let $X_n,Y_n$ be holomorphic solutions of
\begin{equation}\label{eq:amplitude}
 D_nX_n'=a_nX_n,\qquad D_nY_n'=b_nY_n,\qquad D_n=X_n-Y_n.
\end{equation}
If $X_n,Y_n$ have zeros of orders $1,m$ at zero, respectively, for
one fixed integer $m\ge2$, then a subsequence of both functions
converges locally uniformly on $\C$ in the Euclidean metric.
\end{corollary}
\begin{proof}
Put $c_n=a_n-b_n$.
After restricting to sufficiently slowly exhausting disks and omitting
finitely many terms on each compact set, we may assume that $a_n,b_n$
are nowhere zero there. Comparison of orders in \eqref{eq:amplitude}
then shows that every zero of $D_n$ in these disks is a common zero and
is simple. Hence $H_n=X_n/D_n$ extends holomorphically and
\begin{equation}\label{eq:amplitude-H}
 D_n'=c_nH_n+b_n,\qquad
 D_nH_n'=-c_nH_n(H_n-1).
\end{equation}
Elimination gives \eqref{eq:scalar}, so Lemma~\ref{lem:scalar} applies. At the marked point, $H_n(0)=1$.
By Hurwitz's theorem, a locally uniform spherical limit of holomorphic
functions is either holomorphic or identically infinite. The latter
possibility is excluded by the value at zero. Thus a subsequence of
$H_n$ converges locally uniformly in the Euclidean metric.
Since $D_n(0)=0$, the first equation in \eqref{eq:amplitude-H}
gives the same convergence for $D_n$. Finally,
\[
 X_n=D_nH_n,\qquad Y_n=D_n(H_n-1)
\]
give locally uniform Euclidean convergence of $X_n,Y_n$.
\end{proof}

\begin{lemma}\label{lem:tangent}
Let $X,Y$ be meromorphic on $\C$ and satisfy
\[
 (X-Y)X'=\alpha e^{z/2}X,\qquad
 (X-Y)Y'=\beta e^{-z/2}Y,\qquad \alpha\beta\ne0.
\]
Apart from the zero pair, the only solutions are
\[
 (X,Y)=(2\alpha e^{z/2}+C,0)
 \quad\hbox{or}\quad
 (X,Y)=(0,2\beta e^{-z/2}+C).
\]
\end{lemma}
\begin{proof}
Write $D=X-Y$, $a=\alpha e^{z/2}$, $b=\beta e^{-z/2}$ and $c=a-b$.
If $X$ has a pole of order $k$, the first equation forces $D$ to have a
simple zero. Thus $Y$ has the same principal part, and
$c=D(\log(X/Y))'$ vanishes to order at least $k+1$. This contradicts the
simplicity of the zeros of $c$. The same argument applies to $Y$.
Thus $X,Y$ are entire. If $D\equiv0$, the equations give the zero pair.
Otherwise a zero of $D$ is a common zero of $X,Y$, and comparison
of orders in the equation for a nonzero member gives $\ord D=1$.
Hence $H=X/D$ extends holomorphically across every zero of $D$ and is entire.

If $H$ is nonconstant, \eqref{eq:scalar} becomes
\begin{equation}\label{eq:tangent-scalar}
 H(H-1)\frac{H''}{(H')^2}
 -\frac{c'}c\frac{H(H-1)}{H'}-3H+1-\frac bc=0.
\end{equation}
For a polynomial $H$ of degree $d\ge1$, division by $H$ and passage along
the positive real axis gives an unbounded term $-x/(2d)$, with all other
terms bounded.

For transcendental $H$, write $M(r)=\max_{|z|=r}|H(z)|$.
If $H(z)=\sum_{j\ge0}h_jz^j$, its central index is
\[
 \nu(r)=\max\{j:|h_j|r^j=\max_{\ell\ge0}|h_\ell|r^\ell\}.
\]
The local Wiman--Valiron theorem \cite{Hayman74}, in the form of
\cite[Lemma~2.2, (17)--(19)]{Langley05}, gives an exceptional set of
finite logarithmic measure such that, for all sufficiently large $r$
outside this set, there is $z_r$ with $|z_r|=r$ for which
\[
 \nu:=\nu(r)\le(\log M(r))^2,\qquad |H(z_r)|\sim M(r),
\]
and
\[
 H(z)=H(z_r)(z/z_r)^\nu(1+o(1))
 \qquad\bigl(|\log(z/z_r)|\le\nu^{-2/3}\bigr).
\]
On strictly smaller logarithmic disks, Cauchy's estimates on disks of
radius comparable to $r/\nu$ give
\[
 H'/H\sim\nu/z,\qquad HH''/(H')^2\longrightarrow1.
\]

Put $R_r=r\nu^{-2/3}$ and consider the arc
\[
 \mathcal A_r=\{z_re^{it}:|t|\le\tfrac14\nu^{-2/3}\}.
\]
All the preceding estimates hold uniformly on this arc, and
$|H(z)|\sim M(r)$ there. The zeros of
$c=\alpha e^{z/2}-\beta e^{-z/2}$ form a vertical arithmetic
progression with spacing $2\pi$. The arc therefore contains a point
at distance at least $\eta\min(1,R_r)$ from this zero set, for a
constant $\eta>0$ independent of $r$. Indeed, take a subarc of length
comparable to $\min(1,R_r)$. If this subarc were covered by the small
pairwise disjoint disks of that radius about the zeros, connectedness
would place it in a single disk, contradicting its chord length
when $\eta$ is sufficiently small. At the selected point,
\[
 |c'/c|+|b/c|\le C(1+R_r^{-1}),\qquad b/(cH)\longrightarrow0.
\]
The last limit follows from $\nu\le(\log M(r))^2$.
Dividing \eqref{eq:tangent-scalar} by $H$ yields
\begin{equation}\label{eq:WV-balance}
 \frac{c'}c\frac z\nu\longrightarrow-2.
\end{equation}
It follows that $\nu\le Cr+C\nu^{2/3}$, and hence $\nu=O(r)$.
In particular, $R_r\to\infty$.

We can now choose $w_r\in\mathcal A_r$ with $|\Re w_r|\to\infty$.
If $|\Re z_r|\ge r/2$, take $w_r=z_r$; otherwise the horizontal
projection of the arc has length at least $R_r/8$ for large $r$.
Along a subsequence, either $\Re w_r\to+\infty$ or
$\Re w_r\to-\infty$. In these cases $c'/c\to1/2$ or $-1/2$,
respectively. Repeating the derivation of \eqref{eq:WV-balance} at
$w_r$ gives $w_r/\nu\to-4$ or $4$, respectively, contradicting
the sign of its real part. Thus $H$ is constant. The second equation in
\eqref{eq:amplitude-H} gives $H=0$ or $1$, and integration completes the
proof.
\end{proof}

\begin{lemma}\label{lem:transport}
Let $(F_n,G_n)$ share $0,a_2,a_3,\infty$, with $\infty$ CM, and have a
marked zero of type $(1,m)$ at $0$, where $m\ge2$. Suppose that
$\epsilon_n\downarrow0$, $A_0,B_0\in\Cstar$, and
\begin{equation}\label{eq:profile}
 \frac{U_n(z)}{\epsilon_n A_0e^{z/2}}\longrightarrow1,\qquad
 \frac{V_n(z)}{\epsilon_n B_0e^{-z/2}}\longrightarrow1,
 \qquad A_0/B_0=1/m,
\end{equation}
uniformly, for each fixed $R$, on
\begin{equation}\label{eq:rectangles}
 -R\le\Re z\le2\log(1/\epsilon_n)+R,\qquad |\Im z|\le R.
\end{equation}
Assume these rectangles are contained in the domains of the pairs.
No sequence of pairs satisfying these assumptions exists.
\end{lemma}
\begin{proof}
In this proof, $P(w)=w(w-a_2)(w-a_3)$, and $U_n,V_n$ are the
corresponding auxiliary functions.
On compact sets, $\Psi_n\to0$ and $\Phi_n\to m^{-1}e^z$.
Lemma~\ref{lem:normality} applies, since \eqref{eq:profile} ensures local
zero-freeness. Two nonconstant limits would coincide by the Mues identity
and force the limiting ratio to be $1$; a single nonconstant limit is
excluded by the companion argument. The marked value therefore gives
$F_n,G_n\to0$ locally uniformly in the Euclidean metric.

Put $p=P'(0)$ and $Q(w)=P(w)/w$. On slowly exhausting disks the normalized
functions $X_n=F_n/\epsilon_n$, $Y_n=G_n/\epsilon_n$ satisfy
\eqref{eq:amplitude}, with
\[
 a_n=(U_n/\epsilon_n)Q(F_n)\longrightarrow pA_0e^{z/2},\qquad
 b_n=(V_n/\epsilon_n)Q(G_n)\longrightarrow pB_0e^{-z/2}.
\]
Corollary~\ref{cor:amplitude} and Lemma~\ref{lem:tangent}, together with
$X_n'(0)\to pA_0\ne0$, give the unique limits
\begin{equation}\label{eq:small-amplitude-limit}
 F_n/\epsilon_n\longrightarrow2pA_0(e^{z/2}-1),\qquad
 G_n/\epsilon_n\longrightarrow0.
\end{equation}

Write $\alpha=pA_0$, $D_n=F_n-G_n$, $h_n=G_n/D_n$, and
$\mathcal A_n=U_nQ(F_n)$, $\mathcal B_n=V_nQ(G_n)$. Where the maps are
small and $D_n\ne0$, direct differentiation gives
\begin{equation}\label{eq:transport-ode}
 D_n'=\mathcal A_n+(\mathcal A_n-\mathcal B_n)h_n,
 \qquad
 \frac{h_n'}{h_n}=-\frac{(\mathcal A_n-\mathcal B_n)(1+h_n)}{D_n}.
\end{equation}
The function $h_n$ cannot vanish in this region: a zero would give
$G_n=0$, hence $F_n=0$ by sharing, contrary to $D_n\ne0$.

For fixed $R_0>0$, \eqref{eq:small-amplitude-limit} gives
$h_n(R_0)\to0$ and
\[
 \frac{D_n(R_0)}{\epsilon_ne^{R_0/2}}
       \longrightarrow2\alpha(1-e^{-R_0/2}).
\]
On the real segment starting at $R_0$, put
$\tau=\epsilon_ne^{x/2}$ and $W_n=D_n/\tau$. We continue to $\tau=\delta$,
where $\delta>0$ will be chosen small and independent of $n$.
Let $\eta_n\to0$ bound the relative errors in \eqref{eq:profile} on a
fixed-height rectangle containing this segment. On a fixed neighborhood
of $(W_n,h_n)=(2\alpha,0)$, we have
$F_n=\tau W_n(1+h_n)$ and $G_n=\tau W_nh_n$. Consequently
\[
 \frac{\mathcal A_n}{\tau}
      =\alpha+O(\delta+\eta_n),\qquad
 \frac{\mathcal B_n}{\tau}
      =pB_0e^{-x}+O(e^{-x}(\delta+\eta_n)).
\]
Equations~\eqref{eq:transport-ode} therefore give, uniformly on the segment,
\[
 W_n'=-\tfrac12(W_n-2\alpha)+E_n,\qquad
 |E_n|\le C(\delta+|h_n|+\eta_n),
\]
\[
 \frac{h_n'}{h_n}=-\tfrac12+
 O\bigl(\delta+|h_n|+|W_n-2\alpha|+e^{-R_0}+\eta_n\bigr).
\]
Fix the constants on that neighborhood. Choose a radius
$0<r_0<|\alpha|$ sufficiently small, then $b_0>0$ sufficiently small
relative to $r_0$, and then $R_0$ large, $\delta$ small, and $n$ large.
On the region $|W_n-2\alpha|\le r_0$, $|h_n|\le b_0$, these choices give
\[
 \Re(h_n'/h_n)\le-\tfrac14,\qquad |E_n|\le r_0/4,\qquad
 |W_n(R_0)-2\alpha|\le r_0/4,\quad |h_n(R_0)|\le b_0/2.
\]
Thus
\[
 |h_n(x)|\le |h_n(R_0)|e^{-(x-R_0)/4}\le b_0/2,
\]
and variation of constants yields
\[
 \begin{split}
 |W_n(x)-2\alpha|
 &\le e^{-(x-R_0)/2}|W_n(R_0)-2\alpha|
       +\int_{R_0}^x e^{-(x-s)/2}|E_n(s)|\,ds\\
 &\le \frac{r_0}{4}e^{-(x-R_0)/2}
       +\frac{r_0}{2}(1-e^{-(x-R_0)/2})\le r_0/2.
 \end{split}
\]
Both bounds are strict relative to the chosen region. In particular,
$D_n=\tau W_n$ stays nonzero and $F_n,G_n$ stay bounded and small.
The solution therefore continues to
$L_n=2\log(\delta/\epsilon_n)$ without a pole or a zero of $D_n$.
The estimate is independent of the segment length, since the integral
of the exponential kernel is at most $2$.
At this endpoint,
\begin{equation}\label{eq:transport-endpoint}
 G_n(L_n)\to0,\qquad F_n(L_n)\text{ stays near }2\alpha\delta\ne0,
 \qquad |F_n'(L_n)|\ge c_\delta>0.
\end{equation}
The derivative bound follows from
$F_n'=U_nQ(F_n)(1+h_n)$.

After translation by $L_n$, the domains still exhaust the plane and
\[
 U_n(L_n+z)\longrightarrow A_0\delta e^{z/2},\qquad
 V_n(L_n+z)=\frac{B_0\epsilon_n^2}{\delta}e^{-z/2}(1+o(1))
                 \longrightarrow0.
\]
Thus $\Psi_n\to0$ and $\Phi_n\to\infty$ locally. Lemma~\ref{lem:normality}, followed by a diagonal subsequence argument,
gives meromorphic limits on the whole plane. The first is finite at the origin, so convergence
there is Euclidean and the derivative bound in
\eqref{eq:transport-endpoint} makes that limit nonconstant. If the second were nonconstant, the Mues
identity and the limiting ratio would be incompatible. It is therefore
constant, necessarily $0$, contradicting the companion argument.
\end{proof}

\section{The exponential model}\label{sec:exponential}

\begin{proposition}\label{prop:exponential}
Suppose that distinct nonconstant meromorphic functions $f,g$ share
$a_1,a_2,a_3$ IM and $\infty$ CM, and that
\begin{equation}\label{eq:exponential-model}
 U=\kappa e^t,\qquad V=\kappa e^{-t},\qquad \kappa\ne0.
\end{equation}
Then, for some positive integer $q$, there are rational functions $R,S$
such that $f(t)=R(e^{t/q})$ and $g(t)=S(e^{t/q})$.
\end{proposition}

We first establish the growth and asymptotic information needed in its
proof. A proper right sector is a closed subsector of $|\arg t|<\pi/2$;
a proper left sector is defined similarly.

\begin{lemma}\label{lem:sector}
Under \eqref{eq:exponential-model}, $T(r)=O(r)$. For some
$a\in\{a_1,a_2,a_3\}$,
\[
 f(t)\to a,\qquad g(t)\sim-\kappa^{-1}e^t,
 \qquad \frac{f'}{P(f)}\to\kappa^2
\]
uniformly on proper right sectors. On proper left sectors,
\begin{equation}\label{eq:left-asymptotics}
 f(t)\sim-\kappa^{-1}e^{-t},\qquad g/f\to0,
 \qquad \frac{g'}{P(g)}\to-\kappa^2.
\end{equation}
Moreover $\mu=-\kappa^2P'(a)$ is a positive real number.
\end{lemma}
\begin{proof}
Here $\Psi=\kappa^2$ and $\Phi=e^{2t}$. Lemma~\ref{lem:local} shows that
at a finite shared point $\min(m,n)=1$, every common pole is simple,
and all critical values lie among the three finite shared values.
The points with $\max(m,n)\le10$ lie over the nineteen ratio values
$1,2,\ldots,10,1/2,\ldots,1/10$. At each remaining point the sum of the
two multiplicities is at least $12$, so their reduced counting function
is at most $T(r)/2+O(1)$. The truncated second main theorem with three values
\cite[Exercise~2.20, (2.15), p.~46]{Steinmetz17} consequently
gives
\[
 T(r)\le19T(r,e^{2t})+\tfrac12T(r)
             +O(\log(e+rT(r))).
\]
Absorbing the logarithm yields $T(r)=O(r)$ outside a finite-measure set;
monotonicity removes the exception.

At a shared point of modulus $r$ in a proper right or left sector, the
multiplicity ratio has exponentially large or small modulus. But an
$a_j$-point of multiplicity $m$ satisfies
$m\log2\le T(2r,f)+O(1)=O(r)$, and similarly for $g$. Thus all three finite
values are eventually omitted in those sectors. Montel's theorem and
Marty's criterion, applied to the dilates, give
\begin{equation}\label{eq:sector-spherical}
 f^{\#}(t)+g^{\#}(t)=O(|t|^{-1}).
\end{equation}
At a common simple pole, \eqref{eq:pole-value} would imply
$|\kappa|=O(|t|^{-1})$. Hence the sectors are also eventually pole-free.

We claim that $g\to\infty$ on proper right sectors. Otherwise a sequence
of dilates has limits $F,G$ on the right half-plane, with $G$ finite on
a small disk. For $F_r(\zeta)=f(r\zeta)$ and $G_r(\zeta)=g(r\zeta)$,
\[
 (F_r-G_r)F_r'/P(F_r)=r\kappa e^{r\zeta}.
\]
A nonconstant $F$, or a finite constant outside the shared set, is
impossible on an ordinary subdisk. If $F\equiv\infty$, the substitution
$X_r=1/F_r$ makes the left side
$-(1-G_rX_r)X_r'/\prod_j(1-a_jX_r)$, which tends to zero. Thus $F$ is a
finite shared value. Both dilates are then bounded on a smaller disk,
so $\log^+|f'/P(f)|\ge cr$ on a fixed angular arc for every radius in
$[\alpha r,\beta r]$, where $0<\alpha<\beta$. This contradicts the
estimate $m(r,f'/P(f))=O(\log r)$, obtained by partial fractions and
the logarithmic-derivative lemma, at a radius outside its finite-measure
exceptional set.

For $|f|$ large, \eqref{eq:sector-spherical} gives
$|f'/P(f)|\le C/(|t||f|)$. Since $|U|$ grows exponentially, it follows
that $f/g\to0$. The same conclusion is immediate where $f$ stays bounded.
With $y=1/g$ the exact equation is
\[
 y'=\kappa e^{-t}\frac{\prod_j(1-a_jy)}{1-fy}.
\]
Integrating along sector rays towards infinity gives
$y\sim-\kappa e^{-t}$, uniformly on proper sectors. Substitution into
$U=(f-g)f'/P(f)$ yields $f'/P(f)\to\kappa^2$.
Reflection and interchange, $(f,g)\mapsto(g(-t),f(-t))$, preserve
\eqref{eq:exponential-model}; this proves \eqref{eq:left-asymptotics}.

For the right dilates, $F_r'/P(F_r)\sim r\kappa^2$ excludes every
nonconstant limit and every finite constant except a root of $P$.
The limit $F\equiv\infty$ is also excluded: with $X_r=1/F_r$, one has
$F_r'/P(F_r)=-X_rX_r'/\prod_j(1-a_jX_r)\to0$ on compact subsets.
The cluster
set of the continuous dilation path is connected, whereas its possible
limits form a finite set. Hence $f\to a$ for one fixed root $a$.
Thus $f'/(f-a)\to\kappa^2P'(a)$. Integration along every ray in the full
right half-plane gives
\[
 \log|f(re^{i\theta})-a|
   =r\Re\bigl(\kappa^2P'(a)e^{i\theta}\bigr)+o(r).
\]
Its coefficient is nonpositive for $|\theta|<\pi/2$. Since it is nonzero,
$\kappa^2P'(a)$ is negative real.
\end{proof}

\begin{lemma}\label{lem:stable-expansion}
There are holomorphic functions $\mathcal H,\mathcal V$ near $(0,0)$,
with $\mathcal H(X,0)=0$, $\mathcal H_W(0,0)=1$ and
$\mathcal V(0,0)=-\kappa$, and a constant $C\ne0$, such that on an entire
sufficiently far right half-plane
\begin{equation}\label{eq:stable-expansion}
 \begin{split}
 f(t)&=a+\mathcal H(e^{-t},Ce^{-\mu t}),\\
 \frac1{g(t)}&=e^{-t}\mathcal V\bigl(e^{-t},
                      \mathcal H(e^{-t},Ce^{-\mu t})\bigr).
 \end{split}
\end{equation}
\end{lemma}
\begin{proof}
Put $X=e^{-t}$, $u=f-a$ and $1/g=Xv$. The exact analytic system is
\[
 \begin{split}
 X'&=-X,\\
 u'&=-\frac{\kappa vP(a+u)}{1-(a+u)Xv},\\
 v'&=v+\kappa\frac{\prod_j(1-a_jXv)}{1-(a+u)Xv}.
 \end{split}
\]
At the equilibrium $(0,0,-\kappa)$, the eigenvalues are $-1,-\mu,1$,
and the stable subspace projects isomorphically onto the $(X,u)$-plane.
The local time-one map has multipliers $e^{-1},e^{-\mu},e$. The
holomorphic stable-manifold theorem \cite[Theorem~5.4(i)]{Abate10}
therefore gives a two-dimensional local stable manifold, which is a
holomorphic graph $v=\mathcal V(X,u)$ with $\mathcal V(0,0)=-\kappa$.
The local flow commutes with the time-one map. By the characterization
of the stable manifold in terms of forward orbits, the graph is also
invariant under the local flow, after shrinking the neighborhood.
The trajectory supplied by Lemma~\ref{lem:sector} tends to the equilibrium
along the positive real axis; its tail therefore lies on this graph.

On the graph, the factor $P(a+u)$ in the second equation gives
\[
 X'=-X,\qquad u'=\bigl(-\mu+\mathcal R(X,u)\bigr)u,
 \qquad \mathcal R(0,0)=0.
\]
Fix $0<\sigma<\min(1,\mu)$. For small initial data, the positive real-time
flow stays in the graph and satisfies
\[
 |X(s)|+|u(s)|\le e^{-\sigma s}(|X_0|+|u_0|),\qquad s\ge0,
\]
after shrinking the graph so that $|\mathcal R|\le\mu-\sigma$.
Thus
\[
 I(X,u)=\int_0^\infty\mathcal R(X(s),u(s))\dd s
\]
converges locally uniformly in the initial data and is holomorphic.
Set $W(X,u)=u\exp I(X,u)$. The flow property gives $I'=-\mathcal R$,
so $W'=-\mu W$, while $W(X,0)=0$ and $W_u(0,0)=1$.
Its local inverse in the second variable is $u=\mathcal H(X,W)$, with
$\mathcal H(X,0)=0$ and $\mathcal H_W(0,0)=1$.

Along the original trajectory, $W=Ce^{-\mu t}$ for some $C\ne0$;
otherwise $f\equiv a$. This proves \eqref{eq:stable-expansion} near the
positive real ray. Since $\mu>0$ is real, both $e^{-t}$ and $Ce^{-\mu t}$
are uniformly small on a sufficiently far right half-plane. The identity
theorem extends the formulas there. Finally,
$\mathcal H(X,W)=W(1+O(|X|+|W|))$ gives
$f(t)-a\sim Ce^{-\mu t}$ uniformly as $\Re t\to\infty$.
\end{proof}

The next observation concerns continuous families, not arbitrary sequences
of functions with prescribed singular values.

For this lemma, $S(F)$ denotes the closure in $\Chat$ of the critical
and asymptotic values of $F$; omitted values belong to this set.
The restriction of $F$ over $\Chat\setminus S(F)$ is an unbranched covering.
We shall use the covering criterion in \cite[Proposition~1]{Eremenko21}.
No bound on the order is part of the lemma.

\begin{lemma}\label{lem:rigidity}
Let $I$ be a real interval and let $s\mapsto F_s$ be continuous for locally
uniform spherical convergence, where every $F_s$ is a transcendental
meromorphic function on $\C$. Suppose that
\[
 S(F_s)\subset E\qquad(s\in I)
\]
for one finite set $E\subset\Chat$. For every $s_0\in I$, there is an
interval neighborhood $J\subset I$ and continuous functions
$\alpha:J\to\Cstar$, $\beta:J\to\C$ such that
\[
 F_s(\alpha(s)z+\beta(s))=F_{s_0}(z)\quad(z\in\C,
 \ s\in J),\qquad \alpha(s_0)=1,\quad\beta(s_0)=0.
\]
The equality is an equality of meromorphic maps to the sphere.
\end{lemma}
\begin{proof}
Translate the parameter so that $s_0=0$ and enlarge $E$ to contain
$\infty$. Put
\[
 Y=\Chat\setminus E,\qquad X_s=\C\setminus F_s^{-1}(E).
\]
The sets removed from the source are closed and discrete. Thus each
$X_s$ is path-connected. There are no critical or asymptotic values over
$Y$, so the restriction $p_s=F_s|_{X_s}:X_s\to Y$ is an unbranched
covering. It is onto: a value omitted by $F_s$ is a singular value and
belongs to $E$. These facts also follow directly from the inverse
continuation criterion in \cite[Proposition~1 and its proof]{Eremenko21}.

\medskip\noindent\textbf{1. A continuously marked sheet.}
Choose $b\in Y$ and $z_0\in F_0^{-1}(b)$. The value $b$ is finite and
regular. On a sufficiently small closed disk $D$ about $z_0$, the map
$F_0$ is holomorphic and $F_0-b$ has exactly one zero, which is simple.
Spherical convergence to a finite holomorphic function on $D$ implies
Euclidean convergence there for $s$ close to zero; in particular there
are no poles of $F_s$ on $D$. Rouch\'e's theorem gives a unique simple
$b$-point $z_s\in D$. On one fixed connected interval $J$ about zero,
$s\mapsto z_s$ is continuous. For example,
\[
 z_s=\frac1{2\pi i}\int_{\partial D}
           z\frac{F_s'(z)}{F_s(z)-b}\,dz
\]
proves continuity directly, after making the boundary disk choice strict.
All subsequent loop comparisons use this same interval $J$ and this same
basepoint branch.

\medskip\noindent\textbf{2. Stability of the lift of a fixed loop.}
Fix a piecewise smooth loop $\lambda:[0,1]\to Y$ based at $b$. Write
$\widetilde\lambda_s$ for its lift under $p_s$ starting at $z_s$.
We claim that its endpoint is locally continuous at every $s_*\in J$.
The lift $\widetilde\lambda_{s_*}([0,1])$ is compact and contains no
critical point. Cover it by finitely many inverse charts of $F_{s_*}$
and subdivide $[0,1]$ so that each piece of the loop is contained in a
relatively compact target disk of one such chart.

Here persistence of a chart requires no control at infinity. If
$v:V\to U$ is an inverse chart, shrink $V$ and enlarge its compact
source image slightly inside $U$. On the resulting source boundary,
$F_{s_*}(z)-w$ is bounded away from zero uniformly for $w$ in the
smaller closed target disk. Rouch\'e's theorem therefore gives, for
$s$ close to $s_*$, a unique simple solution of $F_s(z)=w$ in that
source domain. These inverses are holomorphic in $w$, continuous in
$s$, and converge uniformly on the closed target disk. At adjacent
subdivision endpoints the continued inverses agree by uniqueness of
the nearby preimage. Applying this construction to the finite chain
of charts proves the claimed endpoint continuity.

If the lift closes at $s_*$, its endpoint and $z_s$ are, for nearby
$s$, the unique $b$-point near $z_{s_*}$ and therefore coincide. If it
does not close, its endpoint and $z_{s_*}$ are distinct and stay
separated under a sufficiently small perturbation. Consequently
\[
 \chi_\lambda(s)=
 \begin{cases}
 1,&\widetilde\lambda_s(1)=z_s,\\
 0,&\widetilde\lambda_s(1)\ne z_s
 \end{cases}
\]
is locally constant on $J$. Connectedness of $J$ makes it constant
on the whole interval.

This argument applies to each fixed loop separately. It does not take
an intersection of infinitely many parameter neighborhoods. Hence it
gives equality of the entire based covering subgroups:
\[
 (p_s)_*\pi_1(X_s,z_s)=(p_0)_*\pi_1(X_0,z_0)
          \quad\text{in }\pi_1(Y,b),\quad s\in J.
\]
Indeed, membership of a loop class in such a subgroup is exactly the
condition that its lift closes.

\medskip\noindent\textbf{3. Extending the covering isomorphism.}
The isomorphism criterion for based connected coverings
\cite[Proposition~1.37, p.~67]{Hatcher02} now gives an
isomorphism $L_s:X_0\to X_s$, uniquely determined by
\[
 F_s\circ L_s=F_0,\qquad L_s(z_0)=z_s.
\]
It is biholomorphic: in inverse charts it is a composition of a local
inverse of $F_s$ with $F_0$, and its inverse has the same property.

Let $a\in\C\setminus X_0$. In a punctured disk about $a$, $L_s$ is
holomorphic and injective. The isolated singularity cannot be essential,
since the great Picard theorem would contradict injectivity. A pole
would have order one, again by injectivity. In that case $L_s$ has an
inverse branch $v_s$ on $|w|>R_s$, with $v_s(w)\to a$, and
\[
 F_s(w)=F_0(v_s(w))\qquad(|w|>R_s).
\]
The right side extends meromorphically to $w=\infty$, because $F_0$
is meromorphic at the finite point $a$. This would make $F_s$ rational,
contrary to the hypothesis. Thus the singularity of $L_s$ at $a$ is
removable. Applying the same argument to $L_s^{-1}$, with the roles
of $F_s$ and $F_0$ reversed, gives entire extensions of both maps.
Their compositions equal the identity on nonempty open sets and hence
everywhere. Therefore $L_s$ is an entire automorphism,
$L_s(z)=\alpha(s)z+\beta(s)$.

Finally, differentiating the intertwining identity at $z_0$ gives
\[
 \alpha(s)=\frac{F_0'(z_0)}{F_s'(z_s)},\qquad
 \beta(s)=z_s-\alpha(s)z_0.
\]
Both coefficients are continuous on $J$, with values $1,0$ at zero.
This proves all assertions.
\end{proof}

We are now ready to present the following. 

\begin{proof}[Proof of Proposition~\ref{prop:exponential}]
Integer imaginary translates $(f(t+2\pi i k),g(t+2\pi i k))$ satisfy the
same coefficient equations. Lemma~\ref{lem:normality} makes this family
normal, since $\Psi=\kappa^2$ and every $1$-point of $\Phi=e^{2t}$ is
simple. Lemma~\ref{lem:stable-expansion}, through \eqref{eq:stable-expansion}, shows that its global limits
are distinct nonconstant sharing pairs and retain the coefficient
identities.

Suppose $\mu$ is irrational. The phases $e^{-2\pi i k\mu}$ are dense on
the unit circle. For each $|\eta|=1$, the closure under locally uniform spherical convergence therefore contains
a unique pair $(F_\eta,G_\eta)$ obtained by replacing $C$ with $C\eta$
in \eqref{eq:stable-expansion}. Uniqueness on the right half-plane and
normality make this family continuous in $\eta$.
Lemma~\ref{lem:sector}, applied to each pair, gives order at most one,
only the three possible finite critical values, and the two distinct
asymptotic values $a$ and $\infty$. The exponential asymptotics also
show that each $F_\eta$ is transcendental. Bergweiler--Eremenko's theorem
\cite[Corollary~3]{BE95} states that a transcendental meromorphic function
of finite order with finitely many critical values has at most $2\rho$ asymptotic values, where $\rho$ is its order;
the count includes infinity. Thus all inverse singular values
of every $F_\eta$ lie in $\{a_1,a_2,a_3,\infty\}$.

By Lemma~\ref{lem:rigidity}, on a short phase interval about $1$,
\[
 F_\eta(\alpha_\eta t+\beta_\eta)=F_1(t),\qquad
 \alpha_\eta\to1,\quad\beta_\eta\to0.
\]
As $t\to-\infty$ along the real axis, the arguments remain
in a proper left sector. The universal asymptotic
\eqref{eq:left-asymptotics} implies
$e^{-(\alpha_\eta-1)t-\beta_\eta}\to1$. Hence
$\alpha_\eta=1$, and $\beta_\eta\in2\pi i\Z$; continuity gives
$\beta_\eta=0$. This contradicts the different nonzero leading
coefficients $C\eta$ on the right. Therefore $\mu=p/q\in\Q_{>0}$.

Formula~\eqref{eq:stable-expansion} gives the common period $2\pi iq$,
first on a half-plane and then globally. Hence $f=R(e^{t/q})$ and
$g=S(e^{t/q})$, where $R,S$ are meromorphic on $\Cstar$.
If $R$ had an essential singularity at either puncture, one generic finite
value $b$ would have infinitely many distinct preimages $x_j$ there.
Each gives a disjoint progression $q\log x_j+2\pi iq\Z$ of $b$-points
of $f$. A fixed progression $z_0+2\pi iq\Z$ has
$r/(\pi q)+O(1)$ points in $|z|\le r$, so its integrated counting
function is $r/(\pi q)+O(\log r)$. Distinct values of $x_j$ give
disjoint progressions. Thus, for each fixed positive integer $M$,
any $M$ of them give
\[
 N(r,b;f)\ge\frac{M}{\pi q}r-C_M\log r
\]
for all sufficiently large $r$, with a constant $C_M$.
If $T(r,f)\le Cr$ for large $r$, choose $M>\pi qC$ and then let
$r\to\infty$, a contradiction. Thus both punctures are meromorphic and
$R$ is rational.
The same argument applies to $S$.
\end{proof}

\section{Rational functions on the punctured plane}\label{sec:rational}

\begin{proposition}\label{prop:rational}
Let $R,S\in\C(t)$ be nonconstant. If they share four distinct values on
$\Cstar$, one CM, then all four are shared CM on $\Cstar$.
No sharing condition is imposed at $0$ or $\infty$.
\end{proposition}

We prove Proposition~\ref{prop:rational} in the following three
subsections. All degrees, multiplicities, and divisors in this section
are those of rational maps on the sphere; the sharing hypotheses are
imposed only on $\Cstar$.

\subsection{Degrees, endpoint behavior, and residues}
We may suppose $R\ne S$ and make the CM value infinity. Denote the
three finite shared values by $a_1,a_2,a_3$ and put
$P(w)=\prod_{j=1}^3(w-a_j)$. Let $C_0$ be the
number of distinct points in the four common fibers in $\Cstar$.
The Riemann--Hurwitz formula gives total ramification $2d-2$ for a
rational map of degree $d$; see
\cite[Section~17.14, Riemann--Hurwitz formula]{Forster81}. Its four specified
fibers therefore contain at least $4d-(2d-2)=2d+2$ distinct points,
and at least $2d$ remain after deleting $0,\infty$. The coincidence divisor of $R,S$ has degree $\deg R+\deg S$.
Indeed, for homogeneous representations $R=[R_0:R_1]$ and
$S=[S_0:S_1]$ without common factors, the nonzero homogeneous
polynomial $R_0S_1-R_1S_0$ has that degree and defines this divisor.
At a common pole, its local multiplicity is computed using $1/R-1/S$. Consequently,
\[
 2\max(\deg R,\deg S)\le C_0\le\deg R+\deg S.
\]
Thus both maps have degree $d$, $C_0=2d$, and equality holds throughout.
Every critical point lies over a shared value, both endpoints map into
the shared set, and every common point is a simple coincidence. There are no endpoint coincidences:
the common points in $\Cstar$ already account for the full degree
$2d$ of the coincidence divisor, so every such point contributes
exactly one and neither endpoint contributes. At finite common points,
$\min(m,n)=1$; at common poles both orders are one and the residues differ.

Put $D=t\,d/dt$ and use the rational auxiliaries
\begin{equation}\label{eq:rational-aux}
 U=(R-S)\frac{DR}{P(R)},\qquad V=(R-S)\frac{DS}{P(S)}.
\end{equation}
They have no zeros or poles on $\Cstar$, hence are monomials.
If at either endpoint both maps are finite, local expansion shows that
both monomials are constants, so both maps are finite at the other
endpoint as well. There is at least one common point over a finite shared value, because
the $2d$ common points include at most $d$ poles. At such a point the
constant ratio $q=U/V$ equals the positive multiplicity ratio $m/n$. A finite
shared value unused at the endpoints by $S$ has total $S$-multiplicity
$d$, whence $qd\le d$; a value unused by $R$ gives $d\le qd$.
Such values exist because there are three finite values and two
endpoints. Therefore $q=1$ and the conclusion follows in this case.

Otherwise the maps have poles at opposite endpoints. The same map
cannot have a pole at both endpoints, since its associated monomial
would then have a zero at both $0$ and $\infty$. Comparing the monomial
orders shows that the two endpoint pole orders agree; denote this order
by $\rho\ge1$. Interchange the maps and rescale $t$ to obtain
\begin{equation}\label{eq:rational-endpoints}
 \begin{gathered}
 R(\infty)=S(0)=\infty,\quad R(0)=a,\quad S(\infty)=b,\\
 U=\kappa t^{-\rho},\qquad V=\kappa t^\rho,\\
 R(t)\sim(\rho/\kappa)t^\rho\ (t\to\infty),\qquad
 S(t)\sim(\rho/\kappa)t^{-\rho}\ (t\to0),\\
 \kappa^2=-\rho\sigma/P'(a)=-\rho\tau/P'(b),
 \end{gathered}
\end{equation}
where $\sigma,\tau$ are the orders at the finite endpoints. In particular,
\begin{equation}\label{eq:rational-ratio}
 t^{2\rho}=n/m>0,\qquad \min(m,n)=1
\end{equation}
at every finite shared point. The number of common poles is $d-\rho$.

If $a\ne b$, normalize $a=0$, $b=1$, and write the third value as $c$.
Equation~\eqref{eq:rational-endpoints} gives
$c=\sigma/(\sigma+\tau)\in(0,1)$ and $\kappa^2<0$.
Consider
\[
 \omega=t^\rho\dd\log\frac{R}{R-1}.
\]
Its finite nonzero residues are $m t_0^\rho$ at $R=0$ and
$-m t_0^\rho$ at $R=1$, all real by \eqref{eq:rational-ratio}.
It is regular at $0$ and at finite poles of $R$, while
$\Res_\infty\omega=\kappa$. The residue theorem forces $\kappa\in\R$,
a contradiction. Hence $a=b$. Normalize this value to $0$ and the others
to $1,c$. The same residue calculation and
\eqref{eq:rational-endpoints} give
\begin{equation}\label{eq:real-normalization}
 c<0,\quad \kappa\in\R\setminus\{0\},\quad \sigma=\tau,
 \quad P(w)=w(w-1)(w-c).
\end{equation}

Assume that the multiplicities still differ over one of the shared values,
and put $f(z)=R(e^z)$, $g(z)=S(e^z)$.
The exponential map is surjective and unramified onto $\Cstar$, so this
pair has the same sharing properties and retains a point of unequal multiplicities. Valiron's lemma \cite[Section~2.1.4, p.~37]{Steinmetz17}
(see also \cite[Chapter~1, Section~6, Theorem~6.1]{GoldbergOstrovskii08})
and $T(r,e^z)=r/\pi$ give
\[
 T(r)=\frac d\pi r+O(1).
\]
Each of the $d-\rho$ common simple poles in $\Cstar$ lifts to a progression
$\log t_0+2\pi i\Z$, whose integrated counting function is
$r/\pi+O(\log r)$. Hence
\[
 N_\infty(r)=\frac{d-\rho}{\pi}r+O(\log r).
\]
Lemma~\ref{lem:counts}, with $L(r)=O(\log r)$, now yields
\[
 d-\rho\le\tfrac45d,\qquad d\le5\rho,
\]
by letting $r\to\infty$ outside the exceptional set.

\subsection{Moments and rotation invariance}
Put $N=2\rho$. For distinct finite shared values $v,w$, direct
substitution of \eqref{eq:rational-aux} gives
\[
 t^N\dd\log\frac{R-v}{R-w}
       -\dd\log\frac{S-v}{S-w}
       =\kappa(v-w)t^{\rho-1}\dd t.
\]
For a finite shared value $v$, let $m_v(x)$ be the multiplicity
of $R-v$ at $x\in\Cstar$, with $m_v(x)=0$ when $R(x)\ne v$.
The poles of $R-v$ and $R-w$ cancel in their quotient, so
\[
 \frac{d}{dt}\log\frac{R(t)-v}{R(t)-w}
 =\frac{\ord_0(R-v)-\ord_0(R-w)}{t}
  +\sum_{x\in\Cstar}\frac{m_v(x)-m_w(x)}{t-x},
\]
where the sum is finite. For $\ell\ge1$, the coefficient of
$t^{-\ell-1}$ in the expansion at infinity is therefore
$\sum_{x\in\Cstar}(m_v(x)-m_w(x))x^\ell$.
The logarithmic derivative involving $S$ is $O(t^{-1})$ at infinity.
Comparing the coefficients of $t^{N-\ell-1}$ in the preceding
differential identity gives
\begin{equation}\label{eq:fiber-moments}
 M_{0,\ell}=M_{1,\ell}=M_{c,\ell},\qquad
 M_{v,\ell}:=\sum_{\substack{x\in\Cstar\\R(x)=v}}m_v(x)x^\ell,
 \quad 1\le\ell<N,\quad\ell\ne N/2.
\end{equation}
The index $\ell=N/2=\rho$ is excluded because it corresponds to the
nonzero term on the right-hand side.
We give the algebraic step turning these moments into rotation invariance.
We use elementary facts about cyclotomic integers and their Galois
conjugates; background may be found in \cite{Washington97}.

Write $\zeta_h=e^{2\pi i/h}$ for every positive integer $h$.
By \eqref{eq:rational-ratio}, the possible
types and locations are
\[
 \begin{array}{c|c|c}
 \text{type}&(m,n)&t\\ \hline
 1&(1,1)&\zeta_N^j\\
 k+&(1,k)&k^{1/N}\zeta_N^j\\
 k-&(k,1)&k^{-1/N}\zeta_N^j\quad(k\ge2).
 \end{array}
\]
For $v=1$ or $c$, compare its fiber with the zero fiber. At type $T$, let
$F_T(X)=\sum_{j=0}^{N-1}\Delta_{T,j}X^j$, where $\Delta_{T,j}$ is the
indicator of the $v$-fiber minus that of the zero fiber at the indicated
location. Thus $\Delta_{T,j}\in\{-1,0,1\}$. If
$B_T=\sum_j|\Delta_{T,j}|$ and $k=\max(m,n)$, then
\[
 kB_T\le2d-\sigma<5N,\qquad B_1\le N.
\]
Equation~\eqref{eq:fiber-moments} says
\begin{equation}\label{eq:occupancy-moments}
 \sum_Tm_T r_T^\ell F_T(\zeta_N^\ell)=0
 \quad(1\le\ell<N,\ \ell\ne N/2),
\end{equation}
where $r_T$ is the positive radius of type $T$ and $m_T$ is its
$R$-multiplicity, as specified in the table.

We claim that $F_T(\zeta_h)=0$ for every divisor $h\mid N$, $h\ge3$,
and every $T$. Use descending induction over these divisors. Denote the
cyclotomic polynomials by $\mathcal C_e$ to distinguish them from the
ratio $\Phi$. By the induction hypothesis,
$\prod_{e\mid N,\ e>h}\mathcal C_e$ divides every $F_T$. At $\zeta_h$ this
product is $(N/h)$ times a unit in $\Z[\zeta_h]$. Indeed, multiplication
by the factors with $e<h$, $e\nmid h$, gives
$(X^N-1)/(X^h-1)$, whose value is $N/h$. Each added factor is a unit:
since $e<h$ and $e\nmid h$, the integral B\'ezout identity in
\cite[Lemma~6, p.~1463]{Dresden12} gives $U,V\in\Z[X]$ such that
$U\mathcal C_e+V\mathcal C_h=1$. Evaluating at $\zeta_h$ gives
$U(\zeta_h)\mathcal C_e(\zeta_h)=1$.

Consequently $F_T(\zeta_h)\in(N/h)\Z[\zeta_h]$. If this value is nonzero,
its algebraic norm shows that some conjugate has modulus at least $N/h$.
All conjugates have modulus at most $B_T$. Therefore
\begin{equation}\label{eq:active-types}
 F_T(\zeta_h)\ne0\quad\Longrightarrow\quad k<5h.
\end{equation}
Since each $F_T$ has integer coefficients, vanishing at $\zeta_h$ is
equivalent to vanishing at all primitive $h$-th roots. Thus only these
active types occur in the primitive $h$-th-root equations.

Set $E=\Q(\zeta_h)$ and adjoin the positive $h$-th roots of the active
integers. The resulting finite Galois group over $E$ acts on each radical
by a character. In \eqref{eq:occupancy-moments}, with $\ell=Ns/h$ and
$\gcd(s,h)=1$, distinct characters separate: their eigenvectors are
linearly independent over $E$.
For completeness, let $K$ be the resulting field and
$G=\Gal(K/E)$. Every radical is an eigenvector for $G$, since
$E$ contains all $h$-th roots of unity. For a character $\chi$
that occurs, the operator
\[
 \frac1{|G|}\sum_{\gamma\in G}\chi(\gamma)^{-1}\gamma
\]
retains exactly the terms with that character. Each character class
therefore satisfies the moment identity separately. Raising
characters to a primitive exponent $s$ does not change the partition,
because $\gcd(s,h)=1$.
Two exterior radicals, or an exterior
and an interior radical, have the same character precisely when their
quotient belongs to $E$.

We use the following elementary restriction. If $\beta>0$, $\beta^h\in\Q$
and $\beta\in E$, then $\beta\in\Q$ for odd $h$, and $\beta^2\in\Q$ for
even $h$. In fact $\Q(\beta)$ is a real Galois subfield of the abelian
extension $E/\Q$, so all its conjugates are real roots of
$X^h-\beta^h$.

Except for $h=3,4,8$, the bound \eqref{eq:active-types} implies that a
character class has at most one exterior type and one interior type,
and the unit type has a class of its own. For odd $h\ge5$ use
$5h<2^h$, and for even $h\ge12$ use $5h<2^{h/2}$. For $h=6$, the real
subfield is $\Q$. For $h=10$, the only additional possibility would
require $\sqrt2\in\Q(\zeta_5)$, whereas its unique quadratic subfield is $\Q(\sqrt5)$.
Indeed, $\operatorname{Gal}(\Q(\zeta_5)/\Q)$ is cyclic of order $4$,
and $x=\zeta_5+\zeta_5^{-1}$ satisfies $x^2+x-1=0$; hence
$\Q(x)=\Q(\sqrt5)$ is that subfield.

A singleton class vanishes by its first primitive moment. For a class
$a+,b-$, put $\theta=(ab)^{1/h}\in E\cap\R$, $\theta>1$,
$A=F_{a+}(\zeta_h)$, $B=F_{b-}(\zeta_h)$. The moments for $s=1,h-1$,
using complex conjugation in the latter, give
\[
 A+(b/\theta)B=0,\qquad aA+\theta B=0.
\]
Their determinant is $\theta-\theta^{h-1}\ne0$.

For $h=3,4$, the real subfield of $\Q(\zeta_h)$ is $\Q$, so two
characters agree exactly when the corresponding quotient of positive
radicals is rational. For $h=8$, the real subfield is $\Q(\sqrt2)$.
Under $k<40$, two distinct exterior types can agree only when their
ratio is $16$ or $1/16$, and an exterior-interior pair can agree only
when its product is $16$ or $256$. These tests, including the unit
type, give exactly the following nonsingleton classes permitted by
\eqref{eq:active-types}:
\[
\begin{array}{c|l}
 h&\text{classes}\\ \hline
 3&\{1,8+,8-\},\ \{2+,4-\},\ \{2-,4+\},\
          \{3+,9-\},\ \{3-,9+\}\\
 4&\{1,16+,16-\},\ \{2+,8-\},\ \{2-,8+\},\
          \{4+,4-\},\ \{9+,9-\}\\
 8&\{1,16+,16-\},\ \{2+,32+,8-\},\
          \{2-,32-,8+\},\ \{4+,4-\}.
\end{array}
\]
Here $k+$ and $k-$ denote the ordered multiplicity types in the preceding
table, not new arithmetic operations. The two-type classes have already been handled. For $h=3$, set
$X_3=F_1(\zeta_3)$, $Y_3=F_{8+}(\zeta_3)$ and
$Z_3=F_{8-}(\zeta_3)$. The triple relations are
$X_3+2Y_3+4Z_3=X_3+4Y_3+2Z_3=0$, whence
$Y_3=Z_3=A$ and $X_3=-6A$.
A nonzero $A\in(N/3)\Z[\zeta_3]$ has modulus at least $N/3$, contradicting
$|X_3|\le N$. For $h=4$, define $X_4,Y_4,Z_4$ in the same way using
the ordered types $1,16+,16-$ at $\zeta_4=i$.
The relations $X_4+2Y_4+8Z_4=X_4+8Y_4+2Z_4=0$ give
$Y_4=Z_4=A$, $X_4=-10A$, and $A\in(N/4)\Z[i]$, again impossible.

For $h=8$, the first two triples have the form
$\{a+,(16a)+,b-\}$, with $(a,b)=(1,16)$ or $(2,8)$, interpreting $1+$ as
the unit type. Divide the primitive moments $s=1,3,5$ by the common
radical and apply the inverse cyclotomic automorphism
$\zeta_8\mapsto\zeta_8^{s^{-1}}$, where $s^{-1}$ is taken modulo $8$.
For the ordered unknowns $F_{a+}(\zeta_8)$,
$F_{(16a)+}(\zeta_8)$ and $F_{b-}(\zeta_8)$, the resulting coefficient
matrix is
\[
 \begin{pmatrix}
 1&\sqrt2&b/\sqrt2\\
 1&-2\sqrt2&-b/(2\sqrt2)\\
 1&-4\sqrt2&-b/(4\sqrt2)
 \end{pmatrix},
 \qquad \det=-15b/4\ne0.
\]
For the inverse triple $\{2-,32-,8+\}$, with the unknowns ordered
accordingly, the matrix is
\[
 \begin{pmatrix}
 1&8\sqrt2&\sqrt2/2\\
 1&-4\sqrt2&-\sqrt2\\
 1&-2\sqrt2&-2\sqrt2
 \end{pmatrix},
 \qquad \det=30.
\]
This completes the induction.

Since $\deg F_T<N$, divisibility by all cyclotomic factors except those
of orders $1,2$ gives
\[
 F_T(X)=(u_T+v_TX)(1+X^2+\cdots+X^{N-2}).
\]
Thus, for each fixed type, the difference of the two fiber
indicators is constant on each parity class. Fix such a class and
write the three indicators as $I_0,I_1,I_c$. At a given location,
at most one is nonzero. Both $I_1-I_0$ and $I_c-I_0$ are constant
on the class, and these differences determine the triple uniquely:
\[
 (I_0,I_1,I_c)\in\{(0,0,0),(1,0,0),(0,1,0),(0,0,1)\}
\]
gives four distinct pairs of differences. Each individual indicator
is therefore constant on the parity class. Each finite shared fiber,
with its ordered multiplicities, is invariant under
$t\mapsto\zeta_\rho t$. Therefore the zero and
pole divisors of $(R-1)/(R-c)$ and $(S-1)/(S-c)$ are rotation invariant.
The quotient of a rotated function by the original is constant; its
value at infinity is $1$. Hence
\[
 R(t)=r(t^\rho),\qquad S(t)=s(t^\rho)
 \quad\hbox{for some }r,s\in\C(t).
\]
The power map is unramified on $\Cstar$, so unequal multiplicities are preserved.
In the descended identities the endpoint pole order is $1$ and the
coefficient is $\kappa/\rho$.

\subsection{Reduction to real rational functions}
It remains to consider \eqref{eq:real-normalization} with $\rho=1$.
All finite shared points are real by \eqref{eq:rational-ratio}.
The quotients $(R-1)/(R-c)$ and $(S-1)/(S-c)$ have real divisors and
real nonzero values at infinity, so $R,S$ are real rational functions.
Replace $t$ by $-t$ if necessary to make $\kappa>0$.
Every critical point of $R$ in $\Cstar$ has type $(m,1)$ with $m>1$,
and hence $|t|<1$; every critical point of $S$ in $\Cstar$ has type
$(1,m)$ with $m>1$, and hence $|t|>1$. The endpoint expansions
and the fact that a simple real pole preserves the sign of the derivative
on its two sides imply
\begin{equation}\label{eq:real-signs}
 R'(t)>0\quad(t\in\R,\ |t|\ge1),\qquad
 S'(t)<0\quad(t\in\R,\ 0<|t|\le1)
\end{equation}
at points where the respective maps are finite.

A common zero of type $(1,m)$, $m>1$, has $|t|>1$ and
$R'(t)=\kappa c/t^2<0$ by \eqref{eq:rational-aux}, a contradiction.
A zero of type $(m,1)$ gives $|t|<1$ and $S'(t)=-\kappa c>0$,
also impossible. Type $(1,1)$ occurs at $t=\pm1$ and gives
$R'(t)-S'(t)=\kappa c<0$, again contradicting \eqref{eq:real-signs}.
Thus $0$ is omitted by both maps on $\Cstar$ and is therefore shared CM.
The functions $R(e^z)$ and $S(e^z)$ now share $0,\infty$ CM and $1,c$ IM.
The two-CM-two-IM theorem
\cite{Gundersen83,Gundersen87} makes all four
values CM. Since the exponential map is surjective and unramified onto
$\Cstar$, the same conclusion holds for $R,S$, contrary to the assumed unequal multiplicities. This completes the proof of Proposition~\ref{prop:rational}.\hfill$\square$

\section{Proof of the main theorem}\label{sec:proof}

We now prove Theorem~\ref{thm:main}.

\begin{proof}
Assume that the multiplicities differ at a common point over one of
the four shared values. Normalize the CM value to infinity and use
Lemma~\ref{lem:periodic} to obtain a periodic counterexample of infinite
order with nonconstant $\Phi$. Proposition~\ref{prop:selection} supplies
a fixed marked value $a$, a type $(1,m)$ with $m\ge2$, and inverse branches
for which \eqref{eq:selected-coefficients}--\eqref{eq:selected-control}
hold. Write $q=1/m$ and pass to a subsequence so that $k_n(0)$ converges
in $\Chat$.

If $k_n(0)\to0$, make the source change $s=k_n(0)\zeta$.
The new coefficients tend locally to $\sqrt q,q^{-1/2}$, and their ratio
tends to $q\ne1$. Their domains exhaust $\C$.
Lemma~\ref{lem:normality} gives global limits. At the marked point the
first derivative tends to $P'(a)\sqrt q\ne0$, so both limits are
nonconstant and retain the unequal multiplicities at the marked point. The auxiliary ratio $U/V$ of the
limiting pair is the constant $q\ne1$, contradicting
Lemma~\ref{lem:constant-ratio}.

If $k_n(0)\to k\in\Cstar$, the original logarithmic coordinates give
limiting coefficients $k^{-1}\sqrt q\,e^{s/2}$ and
$k^{-1}q^{-1/2}e^{-s/2}$. The Mues limit is nonzero and the ratio $qe^s$
has only simple $1$-points. Lemma~\ref{lem:normality} again gives a
nonconstant sharing pair with unequal multiplicities at the marked point on $\C$. The change $s=2t-\log q$ makes its
coefficients $\kappa e^t,\kappa e^{-t}$, where $\kappa=2/k$.
Proposition~\ref{prop:exponential} writes it as a rational pair composed
with an exponential covering. Sharing and the unequal multiplicities descend through
this surjective unramified covering, contradicting
Proposition~\ref{prop:rational}.

Finally suppose $|k_n(0)|\to\infty$. Set
$\epsilon_n=|k_n(0)|^{-1}$ and pass to a subsequence such that
$\epsilon_n\downarrow0$ and
$|k_n(0)|/k_n(0)\to\omega$, $|\omega|=1$. Then
\eqref{eq:profile} holds with $A_0=\omega\sqrt q$ and
$B_0=\omega q^{-1/2}$. Its relative convergence is uniform on every
rectangle \eqref{eq:rectangles}: indeed
\[
 2\log(1/\epsilon_n)=2\log|k_n(0)|\le18B_n^2
                      =o(B_n^6),
\]
and \eqref{eq:selected-control} holds on $|s|<B_n^6/2$.
Translate the marked target value to $0$ and apply
Lemma~\ref{lem:transport}. This excludes the last case.
The contradiction proves equality of the multiplicities over each of the four shared values. Undoing the common target
M\"obius transformation gives the asserted conclusion.
\end{proof}

\appendix
\section{Examples illustrating the hypotheses}\label{sec:tests}

The following examples illustrate the exceptional set in
Lemma~\ref{lem:branches} and the parameter and singular-value
assumptions in Lemma~\ref{lem:rigidity}.

\subsection{Fast oscillation and clustered divisors}
Consider $\Phi(z)=q e^{\lambda z}$, with $q,\lambda\ne0$, and
$\Psi\equiv1$. Here $A=\lambda$, $\Sigma=\varnothing$, and the
$q$-points are $z_k=2\pi i k/\lambda$. For every one of them the exact
inverse logarithmic map is
\[
 \gamma_k(s)=z_k+s/\lambda,\qquad K\equiv\lambda.
\]
At a good point, $|\lambda|>B^{10}$. Therefore
\[
 |\gamma_k(s)-z_k|<\frac{B^6}{2|\lambda|}
        <\frac1{2B^4}<\Delta\qquad(|s|<B^6/2).
\]
The long inverse disk is thus contained in $\disk0R$, even for a center
on the inner boundary. If $|\lambda|\le B^{10}$, the number of
$q$-points in $\overline{\disk0r}$ is at most
$1+r|\lambda|/\pi\le1+rB^{10}$; they may all be exceptions.
This example explains why neither an assertion about every $q$-point
nor a bound independent of the quantity $M$ is being made.

For an example with coalescing divisor points, let $\epsilon\ne0$ and
\[
 \Phi_{n,\epsilon}(z)
       =\left(\frac{z-\epsilon}{z+\epsilon}\right)^n,
 \qquad A_{n,\epsilon}(z)=\frac{2n\epsilon}{z^2-\epsilon^2},
 \qquad n\ge1.
\]
For $q\ne0,1$, its $n$ distinct $q$-points are exactly
\[
 z=\epsilon\frac{1+\omega}{1-\omega},\qquad\omega^n=q.
\]
They can be arbitrarily tightly clustered. At $q=1$ there are $n-1$
finite points, since the root $\omega=1$ represents the point at
infinity. For $0<|\epsilon|<R$, the counting terms alone give
\[
 N(R,\Phi_{n,\epsilon})+N(R,1/\Phi_{n,\epsilon})
       =2n\log(R/|\epsilon|).
\]
Thus collision does not leave the budget fixed. The cluster argument
in Lemma~\ref{lem:branches} does not require the points to remain
separated as $\epsilon\to0$.

A critical $q$-point is deliberately excluded from the good set. For
example, $\Phi(z)=q e^{z^m}$, $m\ge2$, has a $q$-point at zero but
$A(z)=mz^{m-1}$ vanishes there. The equation
$\Phi(\gamma(s))=qe^s$, $\gamma(0)=0$, would imply
$\gamma(s)^m=s$ near zero, which has no holomorphic solution. This
point belongs to $\Sigma$ and is counted among the exceptions.

\subsection{The location of singular values}
The continuous family $F_s(z)=e^z+s$, $s\in\R$, has no finite critical
values, but its finite asymptotic value is $s$. Distinct members cannot
differ by affine precomposition: such a precomposition is surjective
and leaves the omitted-value set unchanged, whereas
$F_s(\C)=\C\setminus\{s\}$. A fixed bound on the number of singular
values is likewise insufficient. Lemma~\ref{lem:rigidity} fixes their
locations in one finite set.

\subsection{A sequence with singular values in a fixed finite set}
There is also a concrete obstruction to replacing the parameter
interval in Lemma~\ref{lem:rigidity} by an arbitrary convergent
sequence. Let $T_n$ be the Chebyshev polynomial, defined by
$T_n(\cos u)=\cos(nu)$, and put
\begin{equation}\label{eq:chebyshev-test}
 F_n(z)=T_n\left(1-\frac{e^{2z}}{2n^2}\right),\qquad
 F_\infty(z)=\cos(e^z).
\end{equation}
Every one of these functions is transcendental entire, and all its
spherical inverse singular values belong to $E=\{-1,1,\infty\}$.
Moreover $F_n\to F_\infty$ locally uniformly, but no $F_n$ is an affine
precomposition of $F_\infty$.

Here are the details. Set
$P_n(w)=T_n(1-w^2/(2n^2))$. The critical values of this polynomial
belong to $\{-1,1\}$: the point $w=0$ maps to $1$, and the other
critical points arise from the zeros $\cos(k\pi/n)$ of $T_n'$.
The restriction
\[
 P_n:P_n^{-1}(\C\setminus\{-1,1\})
             \longrightarrow\C\setminus\{-1,1\}
\]
is a finite unbranched covering, and its source omits zero.
Composing with the restriction of the exponential covering shows
that $F_n$ is a covering over $\C\setminus\{-1,1\}$. The corresponding
statement for $F_\infty$ follows from the cosine covering over the
same twice-punctured plane: $\cos^{-1}(\C\setminus\{-1,1\})$ also
omits zero. The critical and asymptotic values of cosine used here are
recalled in \cite[Section~2, examples on p.~4]{Eremenko21}.

On compact $w$-sets and for sufficiently large $n$,
\[
 T_n\left(1-\frac{w^2}{2n^2}\right)
 =\cos\left(2n\arcsin\frac{w}{2n}\right)\longrightarrow\cos w,
\]
with the local branch of $\arcsin$ at zero. Substituting $w=e^z$
proves local uniform convergence in \eqref{eq:chebyshev-test}.
Each $F_n$ is a nonconstant polynomial in $e^{2z}$ and has order one.
On the other hand,
\[
 F_\infty(x+i\pi/2)=\cosh(e^x),\qquad x\to+\infty,
\]
so $F_\infty$ has infinite order. Order is invariant under affine
precomposition with nonzero slope, proving the assertion.

Thus the family indexed by $\{0\}\cup\{1/n:n\ge1\}$, with value
$F_\infty$ at $0$, is continuous, and all its inverse singular values
lie in the same fixed finite set $E$. Nevertheless, the family is not
locally equivalent by affine precomposition. This parameter space is not an interval.
The fixed-loop indicators in the proof of Lemma~\ref{lem:rigidity}
need not be constant on a disconnected parameter space. This illustrates the role of connectedness in the fixed-loop argument.

\section*{Acknowledgments}

Q.~T. wishes to express his deepest gratitude to Yixin He, who has guided his research on this problem since 2024. His profound mathematical insight, extraordinary generosity with his time, and unwavering patience and encouragement have been invaluable throughout the development of this work.


\begin{thebibliography}{99}

\bibitem{Abate10}
M.~Abate,
\emph{Discrete holomorphic local dynamical systems},
in \emph{Holomorphic Dynamical Systems},
Lecture Notes in Mathematics, vol.~1998,
Springer, Berlin, 2010, pp.~1--55.
\href{https://doi.org/10.1007/978-3-642-13171-4_1}{\nolinkurl{doi:10.1007/978-3-642-13171-4_1}}.

\bibitem{Bergweiler06}
W.~Bergweiler,
\emph{Bloch's principle},
Comput. Methods Funct. Theory \textbf{6} (2006), no.~1, 77--108.
\href{https://doi.org/10.1007/BF03321119}{\nolinkurl{doi:10.1007/BF03321119}}.

\bibitem{BE95}
W.~Bergweiler and A.~Eremenko,
\emph{On the singularities of the inverse to a meromorphic function of
finite order}, Rev. Mat. Iberoamericana \textbf{11} (1995), no.~2,
355--373.
\href{https://doi.org/10.4171/RMI/176}{\nolinkurl{doi:10.4171/RMI/176}}.

\bibitem{Dresden12}
G.~Dresden,
\emph{Resultants of cyclotomic polynomials},
Rocky Mountain J. Math. \textbf{42} (2012), no.~5, 1461--1469.
\href{https://doi.org/10.1216/RMJ-2012-42-5-1461}{\nolinkurl{doi:10.1216/RMJ-2012-42-5-1461}}.

\bibitem{Eremenko21}
A.~Eremenko,
\emph{Singularities of inverse functions},
preprint, \href{https://arxiv.org/abs/2110.06134v1}{arXiv:2110.06134v1},
2021.

\bibitem{Forster81}
O.~Forster,
\emph{Lectures on Riemann Surfaces},
Graduate Texts in Mathematics, vol.~81,
Springer-Verlag, New York, 1981.
\href{https://doi.org/10.1007/978-1-4612-5961-9}{\nolinkurl{doi:10.1007/978-1-4612-5961-9}}.

\bibitem{GoldbergOstrovskii08}
A.~A. Gol'dberg and I.~V. Ostrovskii,
\emph{Value Distribution of Meromorphic Functions},
Translations of Mathematical Monographs, vol.~236,
American Mathematical Society, Providence, RI, 2008.

\bibitem{Gundersen79}
G.~G. Gundersen,
\emph{Meromorphic functions that share three or four values},
J. London Math. Soc. (2) \textbf{20} (1979), no.~3, 457--466.
\href{https://doi.org/10.1112/jlms/s2-20.3.457}{\nolinkurl{doi:10.1112/jlms/s2-20.3.457}}.

\bibitem{Gundersen83}
G.~G. Gundersen,
\emph{Meromorphic functions that share four values},
Trans. Amer. Math. Soc. \textbf{277} (1983), no.~2, 545--567.
\href{https://doi.org/10.1090/S0002-9947-1983-0694375-0}{\nolinkurl{doi:10.1090/S0002-9947-1983-0694375-0}}.

\bibitem{Gundersen87}
G.~G. Gundersen,
\emph{Correction to ``Meromorphic functions that share four values''},
Trans. Amer. Math. Soc. \textbf{304} (1987), no.~2, 847--850.

\bibitem{Gundersen92}
G.~G. Gundersen,
\emph{Meromorphic functions that share three values IM and a fourth
value CM}, Complex Variables Theory Appl. \textbf{20} (1992), nos.~1--4, 99--106.
\href{https://doi.org/10.1080/17476939208814590}{\nolinkurl{doi:10.1080/17476939208814590}}.

\bibitem{Gundersen17}
G.~G. Gundersen,
\emph{Research questions on meromorphic functions and complex
differential equations}, Comput. Methods Funct. Theory \textbf{17}
(2017), no.~2, 195--209.
\href{https://doi.org/10.1007/s40315-016-0178-7}{\nolinkurl{doi:10.1007/s40315-016-0178-7}}.

\bibitem{HalburdKorhonen10}
R.~G. Halburd and R.~J. Korhonen,
\emph{Nondecreasing functions, exceptional sets and generalized Borel lemmas},
J. Aust. Math. Soc. \textbf{88} (2010), no.~3, 353--361.
\href{https://doi.org/10.1017/S1446788710000212}{\nolinkurl{doi:10.1017/S1446788710000212}}.

\bibitem{Hatcher02}
A.~Hatcher,
\emph{Algebraic Topology}, Cambridge University Press, Cambridge, 2002.

\bibitem{Hayman64}
W.~K. Hayman,
\emph{Meromorphic Functions}, Oxford Mathematical Monographs,
Clarendon Press, Oxford, 1964.

\bibitem{Hayman74}
W.~K. Hayman,
\emph{The local growth of power series: a survey of the Wiman--Valiron
method}, Canad. Math. Bull. \textbf{17} (1974), no.~3, 317--358.
\href{https://doi.org/10.4153/CMB-1974-064-0}{\nolinkurl{doi:10.4153/CMB-1974-064-0}}.

\bibitem{HuSuLi26}
L.~Hu, M.~Su and Y.~Li,
\emph{The relationship between meromorphic functions with three IM
sharing values and one CM sharing value},
Acta Math. Sin. (Engl. Ser.) \textbf{42} (2026), no.~7, 1742--1754.
\href{https://doi.org/10.1007/s10114-026-4474-5}{\nolinkurl{doi:10.1007/s10114-026-4474-5}}.

\bibitem{Langley05}
J.~K. Langley,
\emph{Integer points of meromorphic functions},
Comput. Methods Funct. Theory \textbf{5} (2005), no.~2, 253--262.
\href{https://doi.org/10.1007/BF03321097}{\nolinkurl{doi:10.1007/BF03321097}}.

\bibitem{YiLi07}
X.-M. Li and H.-X. Yi,
\emph{Meromorphic functions sharing four values},
Proc. Japan Acad. Ser. A Math. Sci. \textbf{83} (2007), no.~7, 123--128.
\href{https://doi.org/10.3792/pjaa.83.123}{\nolinkurl{doi:10.3792/pjaa.83.123}}.

\bibitem{LiZhaiYi26}
X.-M. Li, Q.-F. Zhai and H.-X. Yi,
\emph{On a question of Gary G. Gundersen concerning meromorphic functions
sharing three distinct values IM and a fourth value CM},
preprint, \href{https://arxiv.org/abs/2402.03248v8}{arXiv:2402.03248v8},
6 January 2026.

\bibitem{LinIshizaki18}
W.~Lin and K.~Ishizaki,
\emph{A ``3IM+1CM'' result for periodic meromorphic functions},
J. Math. Anal. Appl. \textbf{466} (2018), no.~1, 726--732.
\href{https://doi.org/10.1016/j.jmaa.2018.06.010}{\nolinkurl{doi:10.1016/j.jmaa.2018.06.010}}.

\bibitem{Mues89}
E.~Mues,
\emph{Meromorphic functions sharing four values},
Complex Variables Theory Appl. \textbf{12} (1989), nos.~1--4, 169--179.
\href{https://doi.org/10.1080/17476938908814363}{\nolinkurl{doi:10.1080/17476938908814363}}.

\bibitem{Nevanlinna26}
R.~Nevanlinna,
\emph{Einige Eindeutigkeitss\"atze in der Theorie der meromorphen Funktionen},
Acta Math. \textbf{48} (1926), 367--391.
\href{https://doi.org/10.1007/BF02565342}{\nolinkurl{doi:10.1007/BF02565342}}.

\bibitem{Polya21}
G.~P\'olya,
\emph{Bestimmung einer ganzen Funktion endlichen Geschlechts durch
viererlei Stellen}, Mat. Tidsskr. B (1921), 16--21.

\bibitem{Steinmetz12}
N.~Steinmetz,
\emph{Reminiscence of an open problem: remarks on Nevanlinna's
four-value theorem}, Southeast Asian Bull. Math. \textbf{36} (2012),
no.~3, 399--417.

\bibitem{Steinmetz14Corr}
N.~Steinmetz,
\emph{Corrigendum to the paper ``Reminiscence of an open problem:
remarks on Nevanlinna's four-value theorem''}, unpublished corrigendum, 2014, 2~pp.
\url{http://wwwold.mathematik.tu-dortmund.de/steinmetz/Corrigendum.pdf}.

\bibitem{Steinmetz17}
N.~Steinmetz,
\emph{Nevanlinna Theory, Normal Families, and Algebraic Differential
Equations}, Universitext, Springer, Cham, 2017.
\href{https://doi.org/10.1007/978-3-319-59800-0}{\nolinkurl{doi:10.1007/978-3-319-59800-0}}.

\bibitem{Washington97}
L.~C. Washington,
\emph{Introduction to Cyclotomic Fields}, 2nd ed.,
Graduate Texts in Mathematics, vol.~83,
Springer-Verlag, New York, 1997.
\href{https://doi.org/10.1007/978-1-4612-1934-7}{\nolinkurl{doi:10.1007/978-1-4612-1934-7}}.

\bibitem{YangYi03}
C.-C. Yang and H.-X. Yi,
\emph{Uniqueness Theory of Meromorphic Functions},
Mathematics and Its Applications, vol.~557,
Kluwer Academic Publishers, Dordrecht, 2003.

\bibitem{Zalcman75}
L.~Zalcman,
\emph{A heuristic principle in complex function theory},
Amer. Math. Monthly \textbf{82} (1975), no.~8, 813--817.
\href{https://doi.org/10.1080/00029890.1975.11993942}{\nolinkurl{doi:10.1080/00029890.1975.11993942}}.

\bibitem{Zalcman98}
L.~Zalcman,
\emph{Normal families: new perspectives},
Bull. Amer. Math. Soc. (N.S.) \textbf{35} (1998), no.~3, 215--230.
\href{https://doi.org/10.1090/S0273-0979-98-00755-1}{\nolinkurl{doi:10.1090/S0273-0979-98-00755-1}}.

\bibitem{ZhaiLi25}
Q.-F. Zhai and X.-M. Li,
\emph{A uniqueness question of meromorphic functions of finite order
sharing four values},
Period. Ocean Univ. China \textbf{55} (2025), no.~7, 75--86 (Chinese).
\href{https://doi.org/10.16441/j.cnki.hdxb.20240031}{\nolinkurl{doi:10.16441/j.cnki.hdxb.20240031}}.

\end{thebibliography}
\end{document}